\documentclass[reqno,12pt]{amsart}
\usepackage[margin=1.1in, footskip=1cm]{geometry}
\usepackage{amsmath, amsthm, amssymb, booktabs}
\usepackage{mathrsfs}
\usepackage[hyphens]{url}
\usepackage[usenames,dvipsnames]{color}
\pdfpagewidth=\paperwidth
\pdfpageheight=\paperheight

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\begin{document}
\relpenalty=10000
\binoppenalty=10000
\title[Bombieri--Lang and small fractional parts]{Bombieri--Lang and small fractional parts of $\alpha n^k$}
\author[M. Davidson]{Morley Davidson}
\address{Dept.~of Mathematical Sciences, Kent State University, Kent, OH 44242, USA}
\email{mdavidso@kent.edu}
\author[T. D. Wooley]{Trevor D. Wooley}
\address{Dept.~of Mathematics, Purdue University, 150 N. University Street, West
Lafayette, IN 47907-2067, USA}
\email{twooley@purdue.edu}
\date{15 December 2026}

\begin{abstract}
Let $k\geqslant 2$ be an integer, let $\alpha$ be real and let $\varepsilon>0$. Using the truncated height inequality of Vojta over the rational field, we show that $\|\alpha n^k\|<N^{-1/(k+2)+\varepsilon}$ for $\gg N^{1/(k+2)}$ natural numbers $n\leqslant N$ when $N$ is sufficiently large. When $\alpha$ is irrational and $\beta$ is real we also show that $\|\alpha n^k+\beta\|<n^{-1/(k+2)+\varepsilon}$ for infinitely many $n$. For each such $\alpha$ and almost all $\beta$ the best possible localised exponent is $\min\{1,k/(\mu(\alpha)-1)\}$, where $\mu(\alpha)$ is the irrationality exponent of $\alpha$. The proof combines a bound for integral points in a narrow strip with a mean square estimate for dilates by prime powers. Using only weak Bombieri--Lang over the rational field we obtain the exponents $1/12$ and $3/49$ in the two problems for $k=5$ and $6$, respectively, and $1/(3k-1)$ for $k\geqslant 7$. For $k\geqslant 6$ this latter hypothesis also gives the localised exponent $\min\{2/(3k-2),k/(\mu(\alpha)-1)\}$ for almost all shifts. We obtain sharp mean value estimates for Weyl sums with multipliers in several ranges.
\end{abstract}

\maketitle

\section{Introduction}\label{s:intro}

Let $k\geqslant 2$ be an integer, and for a real number $\theta$ let $\|\theta\|$ denote the distance from $\theta$ to the nearest integer. Danicic \cite{Dan1958}, extending work of Heilbronn, showed that for every real number $\alpha$ and every $\varepsilon>0$ one has
\[
\min_{1\leqslant n\leqslant N}\|\alpha n^k\|\ll N^{\varepsilon-2^{1-k}},
\]
with an implied constant depending only on $k$ and $\varepsilon$. A bound of this kind, valid for every $N$, is said to be localised, and a bound for $\|\alpha n^k\|$ that is shown to hold for infinitely many $n$ is said to be unlocalised. Vinogradov's mean value theorem gives the localised exponent $1/(k(k-1))$ for $k\geqslant 6$ \cite[Theorem~2(a)]{Bak2016}. For large $k$ sharper exponents come from estimates for smooth Weyl sums. Among published results, the localised exponents of Br\"udern and Wooley \cite{BW2025} have reciprocals of order $k\log k$. More recently, we have obtained localised exponents of order $1/k$, and in particular the exponent $1/(11k)$ for $k\geqslant 116$ \cite[Theorem~1.5]{DWlin}. Heath-Brown \cite[\S5]{HB1988f} gave a method for unlocalised bounds, which the second author combined with mean value estimates for smooth Weyl sums to obtain the exponent $1/(9.028k)$ for every $k\geqslant 4$ \cite[Corollary~2 to Theorem~1.1]{Woo1993}. Heath-Brown's paper also improves the unlocalised exponent to $(8/3)2^{-k}$ for $k\geqslant 6$, and further improvements for $8\leqslant k\leqslant 20$ are described in the introduction of \cite{BH1991}. Vaughan and Wooley \cite[Theorems~1.2 and~1.3]{VW2000} later computed explicit localised exponents for $7\leqslant k\leqslant 20$ and unlocalised exponents for $8\leqslant k\leqslant 20$ from their estimates for mean values of smooth Weyl sums. Their unlocalised exponents improve on those of Heath-Brown and of \cite{Woo1993} in this range, with reciprocals $57.72$ when $k=8$ and $169.06$ when $k=20$, and their localised exponents have since been superseded by those of \cite{Bak2016} when $k\leqslant 9$ and by those of \cite{BW2025} when $k\geqslant 10$. Without any Diophantine hypothesis, the companion paper \cite{DWweyl} gives the localised exponent $1/U_k$ for $k\geqslant 6$, where $U_k=k^2/2+3k/2+O(1)$ is defined in \cite[Theorem~13.1]{DWweyl} and the deduction is \cite[Corollary~18.3]{DWweyl}. For $6\leqslant k\leqslant 17$ this exponent exceeds each of the localised exponents described above.

Of the two arithmetic assertions that we use in this paper, the first is the following weak form of the conjecture of Bombieri and Lang \cite{Lan1986}.

\begin{theorem}[Weak Bombieri--Lang over $\mathbb{Q}$]\label{thm:BL}
If $V/\mathbb{Q}$ is a smooth projective geometrically integral variety of positive dimension with big canonical bundle, then $V(\mathbb{Q})$ is contained in a proper Zariski closed subset of $V$.
\end{theorem}

Theorem~\ref{thm:BL} follows from Theorem~C of the manuscript \emph{Vojta's conjecture and strong Bombieri--Lang}, which OpenAI released on 12 December 2026 together with accompanying Lean proof sources \cite{OAI2026}. That theorem concerns projective geometrically integral varieties of general type over finitely generated fields of characteristic zero, and their points over finitely generated extensions of the ground field. When the ground field and its extension are both $\mathbb{Q}$ and the boundary is empty, it provides a proper closed subset $E$ of $V$ such that $V$ has only finitely many rational points outside $E$. Hence $V(\mathbb{Q})$ lies in the union of $E$ and of finitely many points, and this union is a proper closed subset of $V$, because $V$ is irreducible and of positive dimension. Alp\"oge has recently announced that he and a collaborator have proved Vojta's conjecture \cite{Voj1987} and, among other results, a qualitative form of the Bombieri--Lang conjecture, and an archive of Lean statements of these results has been released \cite{Alp2026}. The main theorem of \cite{DW2026}, from which we obtain Hypothesis~$K^*$ below, has been formalised in Lean,\footnote{The relevant files are available at\newline \url{https://github.com/morley988/bombieri-lang-to-warings-problem-classical-lean}.} but the arguments of the present paper have not.

For our strongest results we use also the truncated height inequality of \cite[Theorem~A]{OAI2026}, in the case in which the ground field and the field of definition of the point are both $\mathbb{Q}$. The assertion, which we denote by $(V)$, takes the following form. Let $Z$ be a smooth projective geometrically integral variety over $\mathbb{Q}$, let $D$ be a reduced divisor with simple normal crossings and $A$ a big line bundle, and let $\eta>0$. Then
\begin{equation}\label{voj}
 h_{K_Z+D}(x)\leqslant N^{(1)}(D,x)+\eta h_A(x)+O(1)
\end{equation}
for $x\in Z(\mathbb{Q})$ outside a proper closed subset. Here the heights are absolute logarithmic heights, and in $N^{(1)}$ the logarithm of each prime of contact with the boundary is counted just once.

To deduce Theorem~\ref{thm:BL} from $(V)$, we take $D=0$ and $A=K_Z$, with $\eta=1/2$. We then have a bound for the height of a big line bundle outside a proper closed subset. On writing a positive multiple of the bundle as the sum of an ample and an effective divisor, we see from Northcott's theorem that only finitely many rational points remain outside a proper closed subset. We indicate in each argument which of the two assertions we use, and in neither case do we obtain effective constants.

For an irrational real number $\alpha$ we denote by $\mu(\alpha)$ the supremum of the real numbers $u$ for which $|\alpha-a/q|<q^{-u}$ has infinitely many solutions in coprime integers $a$ and $q$ with $q>0$. By Roth's theorem \cite{Rot1955} one has $\mu(\alpha)=2$ for every algebraic irrational $\alpha$.

\begin{theorem}\label{mainfrac}
Assume $(V)$, and for each integer $k\geqslant 2$ put $\theta_k=1/(k+2)$. For every real number $\alpha$, every $N\geqslant 1$ and every $\varepsilon>0$ one has
\begin{equation}\label{hom}
 \min_{1\leqslant n\leqslant N}\|\alpha n^k\|\ll_{k,\varepsilon}N^{-\theta_k+\varepsilon}.
\end{equation}
In fact $\|\alpha n^k\|<N^{-\theta_k+\varepsilon}$ for $\gg_{k,\varepsilon} N^{\theta_k}$ distinct natural numbers $n\leqslant N$ when $N$ is sufficiently large. For irrational $\alpha$ and every real $\beta$, infinitely many positive integers $n$ satisfy
\begin{equation}\label{inh}
 \|\alpha n^k+\beta\|< n^{-\theta_k+\varepsilon}.
\end{equation}
For each irrational $\alpha$ of irrationality exponent at most $k+1$, the left side of \eqref{hom} can be replaced by $\min_{1\leqslant n\leqslant N}\|\alpha n^k+\beta\|$, with an implied constant depending also on $\alpha$, and this holds uniformly in~$\beta$.
\end{theorem}

In Proposition~\ref{prop:shiftmu} we extend the last assertion to $\mu(\alpha)\leqslant 3(k+1)^2/4$ and obtain the sharp localised exponent for almost all $\beta$. More precisely, for each irrational $\alpha$, on writing $\mu=\mu(\alpha)$, we show that for almost all $\beta$ one has
\[
 \liminf_{N\to\infty}
 \frac{-\log\min_{1\leqslant n\leqslant N}\|\alpha n^k+\beta\|}{\log N}
 =\min\{1,k/(\mu-1)\},
\]
where the right hand side is zero when $\mu=\infty$. We bound the Hausdorff dimension of certain sets of exceptional shifts in Corollary~\ref{cor:metricdim}. The corresponding unlocalised exponent is one for almost all $\beta$, whatever the irrationality exponent of $\alpha$, and we determine in Corollary~\ref{metricdim} the Hausdorff dimension of the set of shifts admitting infinitely many approximations of a given order.

We turn now to estimates for which the only geometric input, in the degrees where one is needed, is Theorem~\ref{thm:BL}.

\begin{theorem}\label{thm:local}\label{thm:unlocal}
For each integer $k\geqslant 3$ define $\tau(k)$ by
\[
 \tau(k)=\begin{cases}
 2^{1-k}&\text{when }k=3\text{ or }4,\\
 1/12&\text{when }k=5,\\
 3/49&\text{when }k=6,\\
 1/(3k-1)&\text{when }k\geqslant 7.
 \end{cases}
\]
Then \eqref{hom} and \eqref{inh} hold with $\tau(k)$ in place of $\theta_k$, on assuming weak Bombieri--Lang over $\mathbb{Q}$ when $k\geqslant 5$.
\end{theorem}

\begin{corollary}\label{rem:roth}
Suppose that $k\geqslant 3$ and that $\alpha$ is an irrational number of finite irrationality exponent $\mu$. For $k\geqslant 5$ assume weak Bombieri--Lang over $\mathbb{Q}$. Put
\[
 \lambda(k)=
 \begin{cases}
 1/2&\text{when }k=3,\\
 1/4&\text{when }k=4,\\
 1/6&\text{when }k=5,\\
 2/(3k-2)&\text{when }k\geqslant 6.
 \end{cases}
\]
Then for each $\varepsilon>0$, uniformly for real $\beta$, one has
\begin{equation}\label{eq:weakshift}
 \min_{1\leqslant n\leqslant N}\|\alpha n^k+\beta\|
 \ll_{\alpha,k,\varepsilon} N^{-\sigma+\varepsilon},\qquad
 \sigma=\min\left\{\tau(k),\frac{3k}{4\mu-3}\right\}.
\end{equation}
For almost all $\beta$ the same estimate holds, with an implied constant allowed to depend also on $\beta$, when
\[
 \sigma=\min\left\{\lambda(k),\frac{k}{\mu-1}\right\}.
\]
\end{corollary}

Thus we obtain the full exponent $\tau(k)$ uniformly in the shift provided that $\mu$ does not exceed $3(1+k/\tau(k))/4$. In degrees five and six the upper limits on $\mu$ are $183/4$ and $297/4$, respectively. In particular the estimate with exponent $\tau(k)$ holds for every algebraic irrational $\alpha$, by Roth's theorem. For $\mu\geqslant 1+k/\lambda(k)$ the almost everywhere assertion gives the exact value of the liminf in \eqref{eq:metricshift}, since the upper bound in the proof of Proposition~\ref{prop:shiftmu} is independent of $(V)$.

When $\beta=0$ the unlocalised estimates hold also for rational $\alpha$, since then $\alpha n^k$ is an integer for infinitely many $n$. For $k=3$ and $4$ the exponent in the homogeneous estimate is that of Danicic, and we include these cases in order to treat the dependence on the shift. For $k\geqslant 5$ we compare our results with the estimates cited above in the following table. Its entries are reciprocal exponents, rounded upwards to two decimal places when necessary. The first four rows concern localised estimates, the next two concern unlocalised estimates, and the last two apply to both problems.

\begin{table}[htbp]
\begin{center}
\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrrrrrrrr}
\toprule
degree&5&6&7&8&9&10&11&12\\
\midrule
Heilbronn and Danicic&16&32&64&128&256&512&1024&2048\\
Vinogradov's mean value theorem&--&30&42&56&72&90&110&132\\
Br\"udern and Wooley&--&--&--&--&--&89.89&101.62&113.29\\
\cite[Corollary~18.3]{DWweyl}&--&26.25&33.6&42.93&52.5&63.6&75.43&88.27\\
Heath-Brown&--&24&48&96&192&384&768&1536\\
Vaughan and Wooley&--&--&--&57.72&67.25&76.71&86.18&95.46\\
\midrule
Theorem~\ref{thm:local}&12&16.34&20&23&26&29&32&35\\
Theorem~\ref{mainfrac}&7&8&9&10&11&12&13&14\\
\bottomrule
\end{tabular}
\end{center}
\end{table}

For a fixed real quadratic irrational $\alpha$ the companion paper \cite{DWweyl} gives further estimates on dyadic intervals in degrees four to nine. In particular, by \cite[Theorem~25.4]{DWweyl}, for a polynomial $P$ with real coefficients of degree at most three, one has unconditionally
\[
 \min_{X/2<n\leqslant X}\|\alpha n^5+P(n)\|
 \ll_{\alpha,\varepsilon} X^{-3167/30611+\varepsilon}\qquad(X\geqslant 2).
\]
When $P$ has degree at most two, the argument of \cite[Theorem~19.1]{DWweyl} gives the larger exponent $5/46$ on assuming the classical $abc$ inequality over $\mathbb{Q}$. Both estimates are uniform in the coefficients of $P$.

We indicate briefly how we make use of the two arithmetic assertions in the proofs of our theorems. In \S\ref{sec:strip} we use $(V)$ to study the integral points $(v,n)$ in a narrow strip $|n-\alpha v-z|\leqslant\Delta$ when the product of the distinct primes dividing $v$ is small. The main conclusion, Theorem~\ref{allstrip}, confines all but a small exceptional set to a bounded number of lines. In proving it we require uniform estimates on curves of bounded degree, including a family of elliptic curves. In \S\ref{sec:proofs} we apply Theorem~\ref{allstrip} with $v=p^k$, where $p$ runs over primes. Combining this result with the mean square estimate for dilates by prime powers in Lemma~\ref{lem:variance}, we obtain Theorem~\ref{mainfrac}.

We turn next to the consequences of Hypothesis~$K^*$. We write $M_k(P)$ for the number of solutions of
\[
 x_1^k+\dots+x_k^k=y_1^k+\dots+y_k^k
\]
in natural numbers $x_i$ and $y_i$ not exceeding $P$. The hypothesis asserts that $M_k(P)\ll P^{k+\varepsilon}$ for every $\varepsilon>0$. By orthogonality this is equivalent to
\[
 \int_0^1\left|\sum_{1\leqslant y\leqslant P}e(\theta y^k)\right|^{2k}\,\mathrm{d}\theta
 \ll_{k,\varepsilon}P^{k+\varepsilon},
\]
where we write $e(\theta)=e^{2\pi i\theta}$. In \S\ref{sec:sampling} we use this alone to obtain the exponent $k/(4k^2-4k+3)$ in both problems. The proof follows the method of Heath-Brown \cite[\S5]{HB1988f} in considering products $py$, but counts pairs of frequencies $\alpha hp^k$ lying in short intervals. Theorem~\ref{weak2} improves this estimate by using the uniformity result of \cite[Proposition~2.1]{DW2026} for families of varieties of general type. We complete the proofs of Theorem~\ref{thm:local} and Corollary~\ref{rem:roth} in \S\ref{sec:weak}, using also estimates for Weyl sums with multipliers from \cite[\S18]{DWweyl}. The underlying pointwise estimate is given in \cite[Theorem~1.2]{DWweyl}, and the multiplier argument uses, for $k\geqslant 6$, the geometric estimates of \cite[Theorem~1.6]{DWtan}. In \S\ref{s:limits} we apply the same construction to a mean value $U_s$ arising in \cite{Woo1993}. In particular we show that $U_k(P,H,R)\ll H^{2k-1}P^{k+\varepsilon}$ without any need for a smoothness restriction.

We write $\mathbb{T}=\mathbb{R}/\mathbb{Z}$ and denote by $\operatorname{rad}(v)$ the product of the distinct primes dividing the nonzero integer $v$.

In discussing rational approximations it is convenient to introduce the quantity
\[
 \mathcal{R}_N(\alpha)=\min_{q\geqslant 1,\ q\in\mathbb{Z}}\bigl(q+N^k\|q\alpha\|\bigr).
\]
For any convergent $a/Q$ to $\alpha$ we have
\begin{equation}\label{conv}
 \mathcal{R}_N(\alpha)\geqslant\tfrac12\min(Q,N^k/Q).
\end{equation}
To see this, observe that when $q<Q/2$ the cross determinant is nonzero, whence $\|q\alpha\|>1/(2Q)$. If $\alpha$ has irrationality exponent at most $k$, we have for every $\xi>0$ the inequality $\|q\alpha\|\gg_{\alpha,\xi}q^{1-k-\xi}$, from which we deduce that $\mathcal{R}_N(\alpha)\gg_{\alpha,\xi} N^{k/(k+\xi)}$.

Work on this paper was conducted while the second author was supported by National Science Foundation grant \mbox{DMS-2502625}.

\section{A height argument for narrow strips}\label{sec:strip}

In applying our estimate for the number of integral points in a strip we shall need uniformity in its position. We therefore include the parameters determining the strip among the coordinates to which we apply the height inequality.
\subsection*{Height conventions}
We first describe how we estimate the height on the left hand side of \eqref{voj} by means of differential forms. On a smooth projective pair $(Z,D)$ of dimension $l$ with normal crossings, the determinant of the sheaf of differentials with logarithmic poles along $D$ is $\mathcal{O}(K_Z+D)$. In the usual local coordinates a basis consists of $dz_j/z_j$ along the boundary and $dz_j$ in the remaining coordinates. At a rational point $x$ off the poles and zeros of a rational top form $\omega$ one has
\begin{equation}\label{metrics}
 h_{K_Z+D}(x)=-\sum_\nu\log|\omega(x)|_\nu+O(1),
\end{equation}
where the norms on the line bundle are taken from a fixed model at good primes and from fixed metrics elsewhere. In this description of a Weil height the product formula gives independence of the choice of nonzero rational section. A wedge of regular logarithmic differentials has bounded norm on compact charts, with bound one at good primes for integral charts. In particular, the form $d\log f=df/f$ is logarithmically regular if the zeros and poles of $f$ are supported on $D$. If $f$ is a morphism to $\mathbb{P}^1$ and its polar divisor is supported there, then $df$ has norm $O(\max(1,|f|_\nu))$, by using $df=-f\,d\log(1/f)$ near infinity. These bounds have constant one outside a fixed finite set of places. We use them on a resolution of the relevant projective compactification, resolving the specified rational maps and the boundary simultaneously in characteristic zero. Since we take for $D$ only the reduced inverse image of the specified boundary, a centre away from its support makes no additional contribution to the truncated counting function.

\begin{lemma}[A polynomial in two variables]\label{bulk}
Assume $(V)$ for rational points, and let $B$ and $\eta$ be fixed positive numbers. Let $P\geqslant 2$ and $0<\Delta<1$, and let $R\geqslant 1$ satisfy $R\Delta\leqslant P^{-\eta}$. For real numbers $\alpha$ and $z$ with $\max\{|\alpha|,|z|\}\leqslant 2$, all integral points
\begin{equation}\label{strip}
 1\leqslant v\leqslant P^B,\quad \operatorname{rad}(v)\leqslant R,\qquad
 |n-\alpha v-z|\leqslant\Delta
\end{equation}
lie on the zero locus of a nonzero polynomial in $v$ and $n$ of degree $O_{B,\eta}(1)$. The polynomial may depend on the set of points.
\end{lemma}

\begin{proof}
Since the radical of an integer does not exceed its absolute value, when $R>P^B$ we may replace it by $P^B$. We may then enlarge $\Delta$ to $P^{-\eta}/R$, since this can only increase the set of points under consideration. Take $m$ copies of the affine plane with coordinates $v_i$ and $n_i$, and two additional coordinates $A$ and $B_1$. On the product of the $2m+2$ projective lines, take the boundary of all coordinate infinities and all $v_i=0$. On writing $w_i=n_i-A v_i-B_1$, we resolve the maps to $\mathbb{P}^1$ given by the $w_i$ and the map to $\mathbb{P}^{m-1}$ given by $[w_1:\cdots:w_m]$, keeping the open set of finite coordinates, nonzero $v_i$ and some $w_i\ne0$ unchanged. On the resulting smooth pair we apply the preceding height conventions to the differential form
\[
 \omega=dA\wedge dB_1\wedge
          \bigwedge_{i=1}^m(d\log v_i\wedge dn_i).
\]
Take $A$ and $B_1$ rational with common denominator $L=\lceil P^{C}\rceil$, where $C>2B+\eta+3$ is fixed before choosing $m$, and
\[
 |A-\alpha|\leqslant\Delta/P^B,\qquad |B_1-z|\leqslant\Delta.
\]
Our choice of the denominator allows us to make $\gg P$ independent choices for each of the two coordinates. At the finite places the original form gives a total contribution in \eqref{metrics} of at least $-2\log L-O_m(1)$, since $v_i$ and $n_i$ are integral. At the real place $dn_i$ can be replaced inside the wedge by $dw_i$. Choosing $|w_j|\ne0$ maximal, we can write the exterior product of these $m$ differentials, up to sign, as
\[
 w_j^{m-1}\,dw_j\wedge\bigwedge_{i\ne j}d(w_i/w_j).
\]
All the differentiated functions here are bounded on the indicated real charts, and their differentials have bounded norm since the maps were resolved. Since the remaining $d\log v_i$ are logarithmically regular and $A$ and $B_1$ are bounded, the contribution of the real place is at least $(m-1)\log(1/\Delta)-O_m(1)$.

The truncated count is at most $m\log R+\log L+O_m(1)$ by the boundary support. Taking the pullback of the sum of coordinate hyperplanes as big bundle gives height $O_{m,B,C}(\log P)$. Consequently, off a fixed proper closed set, \eqref{voj} with a sufficiently small loss gives
\[
 (m-1)\log(1/\Delta)\leqslant m\log R+3\log L+\log P+O_{m,B,\eta}(1).
\]
Since $\log(1/\Delta)\geqslant\log R+\eta\log P$ and $R\leqslant P^B$, this is impossible for large $P$ upon choosing $m$ large enough.

The image of the exceptional locus, enlarged by the indeterminacy locus, is contained in the zero set of a fixed nonzero polynomial on the original affine space. It vanishes on the Cartesian power of the points in \eqref{strip} times the two rational grids, including tuples with all $w_i=0$. Interpolate first in $A$ and $B_1$ to obtain a nonzero equation on the $m$-fold power of the set. If restriction of polynomials of the resulting bounded degree in two variables to the original set were injective, so also would be its $m$-fold tensor power, contrary to the equation just obtained. When $P$ is bounded the conclusion follows on increasing the degree, since there are then only boundedly many possible first coordinates.
\end{proof}

\subsection{Integral points on curves of bounded degree}

The degree of the polynomial in Lemma~\ref{bulk} is bounded, though the polynomial itself may vary with the set of points. We therefore require a result uniform over all plane curves of a given degree. In the argument for curves of genus one we shall need the height inequality only for rational points.

\begin{lemma}\label{lem:curves}
Assume $(V)$, and let $d\geqslant 1$ and $B>0$ be fixed. Let $P\geqslant 2$ and let $S$ be a set of distinct integral points $(v,n)$, with $\max\{|v|,|n|\}\leqslant P^B$, on an affine plane curve of degree at most $d$. For each $\varepsilon>0$ one can partition $S$ into $O_{d,B,\varepsilon}(P^\varepsilon)$ sets, each a singleton or of the form
\[
 \{(V(t),N(t)):t\in I\},\qquad
 V,N\in\mathbb{Z}[t],\quad \deg V,\deg N\leqslant d,\quad I\subset\mathbb{Z}.
\]
The coefficients and the parameters have absolute value at most $P^{O_{d,B}(1)}$. In the second case the parametrisation is birational onto a component of the given curve.
\end{lemma}

\begin{proof}
Work on one geometric irreducible component $C$ at a time, of degree $a\leqslant d$. If it contains more than $a^2$ of our points, its defining polynomial is unique up to a scalar among polynomials of degree at most $a$ vanishing at them, by B\'ezout's theorem. Taking minors of the evaluation matrix therefore gives an integral equation of height at most $P^{O_{d,B}(1)}$. On removing the $O_d(1)$ singular points, we may lift each of the remaining points uniquely to a rational point of the smooth projective normalisation.

We record the height bounds that we shall use, writing $h$ for the absolute logarithmic height. For a curve of geometric genus zero we can use a birational parametrisation by three integral binary forms of degree $a$ without a common projective zero, with coefficients $\leqslant P^{O_{d,B}(1)}$ in absolute value. The parameters of our points have $h\ll_{d,B}\log P$. For genus one we can likewise take a short Weierstrass model over $\mathbb{Q}$ with coefficients and images of the points of logarithmic height $O_{d,B}(\log P)$. To justify the uniformity of these choices we mark one of the smooth rational points as origin in the parameter space of plane curves of degree $a$. We then pass to the normalisation of the generic curve over each irreducible base, retaining the marked point. In genus zero the linear system of the point identifies the normalisation with $\mathbb{P}^1$, and the pullback of the plane hyperplane bundle has degree $a$. In genus one the spaces of functions with poles of orders at most two and three at the point give a Weierstrass equation. These constructions and the inverse maps are defined over the function field of the base. After shrinking to a dense open they specialise to the stated maps, by spreading out the smooth normalisation, its finite birational morphism and the isomorphisms of smooth curves. Noetherian induction gives finitely many such strata over $\mathbb{Q}$. On each we use finitely many affine charts of the maps, including the inverse on the smooth plane locus. The claimed height bounds now follow by evaluating fixed rational functions of the coefficients of the equation, the marked point and the point in question. They are preserved on clearing a common denominator in the binary forms.

\smallskip
\noindent\emph{Positive genus.}
For genus at least two the uniformity theorem of Caporaso, Harris and Mazur \cite{CHM} gives $O_d(1)$ points. For this application over $\mathbb{Q}$, the correlation theorem in \cite{CHM} gives the general type targets and dominant rational maps over $\mathbb{Q}$. Weak Lang on these targets follows from $(V)$ with empty boundary and a big canonical bundle.

In treating the case of genus one we shall in fact establish a uniform $O_{d,B,\varepsilon}(P^\varepsilon)$ bound for rational points of logarithmic height $O_{d,B}(\log P)$ on short Weierstrass equations of the stated size. We write the equation in the form
\[
 E:\quad y^2=x^3+a x+b,\qquad \Delta=-4a^3-27b^2\ne0.
\]
As in the parameter argument above, we work on a smooth dense chart $U$ of an irreducible coefficient base over $\mathbb{Q}$, and treat closed complements by Noetherian induction. Take a smooth projective model $B_0$ of the base containing this chart, and a rational top form $\nu$ regular and nowhere zero there. We may shrink the chart so that $a$ and $b$, together with $\Delta^{-1}$, are regular on $U$ and the complement is supported on a divisor. Let $A$ be a fixed effective divisor supported on the complement bounding the poles of $\nu$. The base point has height $O_{B_0,d,B}(\log P)$ for every fixed height used here, by the rational map from the coefficient chart.

For a sufficiently large multiple $m$ of twelve take the $m$-fold product of the smooth projective family over $U$, and blow up its relative small diagonal. Compactify over $B_0$ and resolve, preserving the smooth open just constructed, with the reduced preimage $D$ of the base complement a normal crossings divisor. Write $M$ for this model and $\pi:M\to B_0$ for the projection, and $F$ for the closure of the exceptional divisor over $U$. We claim that
\begin{equation}\label{eq:ellipticlog}
 K_M+D+\pi^* A\sim (m-2)F+G
\end{equation}
for an effective divisor $G$ supported over $B_0\setminus U$.

In order to establish this assertion we consider the rational differential form
\[
 \Omega=\Delta^{m/12}\nu\wedge\bigwedge_{i=1}^m\frac{dx_i}{y_i}.
\]
Over $U$ the relative differentials are invariant and nowhere zero, and the blowup has discrepancy $m-2$. To check poles along a component of $D$, pass temporarily to a finite extension of the base function field splitting the cubic, and adjoin square roots of the differences of its roots. This extension is used only to check orders of a differential form. For an extended divisorial valuation, order the roots $e_i$ $(1\leqslant i\leqslant 3)$ so that $e_2-e_1$ has least valuation among the differences. Write $c^2=e_2-e_1$ and $v=(e_3-e_1)/c^2$, so that $v$ is integral at this valuation. On making the substitutions $x=e_1+c^2 X$ and $y=c^3Y$ we obtain
\[
 Y^2=X(X-1)(X-v),\qquad
 \Omega=\bigl(v^2(1-v)^2\bigr)^{m/12}\nu
 \wedge\bigwedge_{i=1}^m\frac{dX_i}{Y_i}.
\]
Indeed, since $\Delta=c^{12}v^2(1-v)^2$ and the exterior product of a base differential with $\nu$ is zero, the power of $\Delta$ cancels the factors introduced by the change of variables in all the copies.

The projective cubic model with parameter $v$ has a centre for each factor at the valuation by properness. At a smooth point of the fibre the invariant differential is regular modulo base differentials, including at infinity. At a node with colliding roots $a_1$ and $a_2$, divide $Y$ by the square root of the remaining unit factor after an \'etale extension, writing $W^2=(X-a_1)(X-a_2)$. The invariant differential is now expressed in terms of a logarithmic differential, since modulo base differentials we have
\[
 \frac{dX}{W}=d\log\bigl(X-(a_1+a_2)/2+W\bigr).
\]
Thus after clearing the base poles by $\pi^*A$, the displayed form has at most a logarithmic pole at the extended valuation. In fact each logarithmic differential is regular plus a scalar multiple of the logarithmic differential of a uniformizer, and the latter occurs at most once in a nonzero wedge. The same pole bound holds at the original valuation, since for a divisorial extension of ramification index $e$ one has $\operatorname{ord}_{\mathrm{up}}(\Omega)+1=e(\operatorname{ord}_{\mathrm{down}}(\Omega)+1)$, by the ramification formula in characteristic zero. Combining this bound with the calculation of the discrepancy over the open set proves \eqref{eq:ellipticlog}.

As big bundle use the pullback of an ample bundle on the closure of the original product in $B_0\times(\mathbb{P}^2)^m$, arranging a morphism to this closure in the resolution. Its height on our tuples is $O_{B_0,d,B,m}(\log P)$. The truncated count for $D$ and the cost of $\pi^* A$ together are $O_{B_0,d,B}(\log P)+O_m(1)$, with coefficient independent of $m$, since only the base point is involved. Hence $(V)$ for rational points with a sufficiently small loss gives
\begin{equation}\label{eq:ellipticupper}
 (m-2)h_F\leqslant C_{B_0,d,B}\log P+O_{B_0,d,B,m}(1)
\end{equation}
off a fixed proper closed subset, with $C_{B_0,d,B}$ independent of $m$.

In order to obtain a lower bound for the exceptional height we put $\theta=\varepsilon/4$ and choose a rational prime $P^\theta<\ell<2P^\theta$ away from the finitely many excluded model primes and at which the base point reduces into $U$ and the cubic has good reduction. The product of primes excluded by the base point and equation is $P^{O_{B_0,d,B}(1)}$, so such a prime exists for large $P$. The cubic has $O(P^{2\theta})$ possible projective reductions by the ambient plane bound. For a tuple of distinct points in one residue class, its lift reduces into $F$ at $\ell$ by the ideal of the diagonal. Consequently $h_F\geqslant\log\ell-O_m(1)$, and on arranging that $(m-2)\theta>C_{B_0,d,B}$ we obtain a contradiction to \eqref{eq:ellipticupper} for large $P$.

It follows that all these tuples lie in the exceptional set, whose image in the product before blowing up is proper and closed. The base points over which this image contains the whole fibre lie in a proper closed subset, by upper semicontinuity of fibre dimension. Elsewhere at least one of a fixed finite set of affine equations restricts to a nonzero function on $E^m$. Multiply it by $\prod_{i<j}(x_i-x_j)$, and omit the point at infinity. This nonzero function vanishes on the entire Cartesian power of the residue class, and has bounded pole degree in each variable. Applying the bound on zeros of a function on a curve one variable at a time gives a bounded number of points per class. Summing over the classes and repeating on the remaining proper closed base subsets proves the required estimate. For a zero-dimensional base the argument needs no further induction.

\smallskip
\noindent\emph{Genus zero with at least two points at infinity on the normalisation.}
Write the parametrisation as $(F_1/F_0,F_2/F_0)$ in primitive integral arguments $(b,c)$. Then $F_0(b,c)$ divides a fixed nonzero integer $R$ of size $P^{O_{d,B}(1)}$. Indeed, take the resultant of $F_0$ and $F_1+jF_2$ for some $0\leqslant j\leqslant a$ making them coprime. The resultant identities and $(b,c)=1$ give the assertion by integrality. Over a splitting field of degree at most $a!$, factor an integer multiple $qF_0$ into integral linear forms, with $q$ and all conjugate coefficients bounded in absolute value by $P^{O_{d,B}(1)}$. The bounds for the coefficients follow on clearing denominators of the roots. Since there are at least two points at infinity, we may choose two nonproportional factors. Each value generates an ideal dividing $(qR)$, with $O_{d,B,\varepsilon}(P^\varepsilon)$ choices by the divisor bound in bounded degree. For each ideal there are at most $(1+\log P)^{O_d(1)}$ possible generators of the prescribed size up to a bounded factor. Indeed, their ratios are units with logarithmic coordinates in a box of sidelength $O_{d,B}(\log P)$. Distinct logarithmic vectors are uniformly separated by Northcott's theorem for units of bounded degree, and the torsion is bounded. Since the values of the two linear forms determine $(b,c)$, the result in this case follows on adjusting $\varepsilon$.

\smallskip
\noindent\emph{Genus zero with one point at infinity.}
The unique root of $F_0$ is rational, so a rational change of parameter of height $P^{O_{d,B}(1)}$ sends it to infinity. This gives two polynomials $f$ and $g$ in $\mathbb{Q}[t]$ of degree at most $d$, with coefficients and rational parameters of logarithmic height $O_{d,B}(\log P)$. We explain how to make the parameters and coefficients integral simultaneously.

For a prime $\ell$ and a nonconstant $f$, the set $\{t\in\mathbb{Q}_\ell:|f(t)|_\ell\leqslant 1\}$ is a union of at most $\deg f$ balls. On each ball the polynomial in the rescaled integral variable has integral coefficients. To see this, write $f=A\prod_j(t-a_j)$ over $\overline{\mathbb{Q}}_\ell$. For each $t$ in the set we choose a nearest root $a_i$ and put $R=|t-a_i|_\ell$, so that
\[
 |A|_\ell\prod_j\max(R,|a_i-a_j|_\ell)=|f(t)|_\ell.
\]
By multiplicativity the left hand side is the Gauss norm of the polynomial on the ball of radius $R$ about $a_i$. We enlarge this ball to the greatest radius for which the norm is at most one. Its intersection with $\mathbb{Q}_\ell$ is empty or a ball with the asserted coefficient property. Intersect the resulting balls for $f$ and $g$, ignoring integral constants. Except at primes dividing the denominators or a nonzero leading coefficient, the allowed set is exactly $\mathbb{Z}_\ell$. Since the product of the exceptional primes is $P^{O_{d,B}(1)}$, we see that the number of simultaneous choices of balls is $O_{d,B,\varepsilon}(P^\varepsilon)$ by the divisor bound.

For each nonempty group choose one parameter $t_0$ from it and write the chosen balls as $t_0+\ell^{e_\ell}\mathbb{Z}_\ell$. On putting $w=\prod_\ell\ell^{e_\ell}$, we find that every parameter in the group is $t_0+wz$ with $z\in\mathbb{Z}$, and that the polynomials $V(z)=f(t_0+wz)$ and $N(z)=g(t_0+wz)$ have integral coefficients. To check sizes, we may take maximal allowed balls with the coefficient property by inclusion. If $c_j$ runs over the nonconstant Taylor coefficients of both polynomials about $t_0$, omitting zeros, the least admissible exponent is
\[
 e_\ell=\max_j\left\lceil-\operatorname{ord}_\ell(c_j)/j\right\rceil .
\]
Enlarging individual balls to these maximal balls preserves the bound on their number. Since all $c_j$ have logarithmic heights $O_{d,B}(\log P)$, so does $w$, and the required bounds follow.
\end{proof}

\subsection{The length of the parameter interval}
We next estimate the length of an interval containing many of the parameters furnished by Lemma~\ref{lem:curves}. By considering several values of the same polynomial together we can arrange that the contribution of its coefficients to the height bound is independent of the number of parameters.

\begin{lemma}\label{tspan}
Assume $(V)$ for rational points, let $d\geqslant 1$ be a fixed integer, and let $B\geqslant 1$ and $\xi>0$ be fixed real numbers. Suppose that $P\geqslant 2$ and $1\leqslant T\leqslant P^B$. Let $V\in\mathbb{Z}[t]$ be a nonzero polynomial of degree at most $d$ and coefficients of absolute value at most $P^B$. Writing $\operatorname{den}$ for the positive reduced denominator, for all but $O_{d,B,\xi}(1)$ integers $t\in[0,T]$ with $V(t)\ne0$ we have
\begin{equation}\label{lowerT}
 \operatorname{den}\bigl(V'(t)/V(t)\bigr)
 \leqslant T P^\xi\operatorname{rad}(V(t)).
\end{equation}
Moreover we may omit from the radical any common set $\mathcal{S}$ of primes with $\prod_{\ell\in\mathcal{S}}\ell\leqslant P^B$, chosen before counting the exceptional integers.
\end{lemma}

\begin{proof}
We argue on the affine coefficient space, using induction on the dimension of a closed irreducible parameter subvariety $B_0$ over $\mathbb{Q}$. Since the zero polynomial may be excluded, we may work on a smooth dense open subset of $B_0$ on which the coefficients are regular, and take a smooth projective model containing this open subset. A smooth irreducible stratum over $\mathbb{Q}$ with a rational point is geometrically integral, and strata without rational points require no estimate. Restricting the open set further, we may suppose that a rational top form $\nu$ on the model is regular and nowhere vanishing there, since the complementary closed subvarieties may be treated by induction. All fixed heights of the base point here are $O_{B_0,d,B}(\log P)$, since its map from the coefficient chart is rational and we have restricted to its domain of definition.

Take $m$ copies of the parameter line over this base and compactify by $(\mathbb{P}^1)^m$. Resolve with boundary $D$ the reduced inverse image of the base complement, all $t_i=\infty$, and all closures of $V(t_i)=0$. The base boundary may be made normal crossings first. We take the resolution to be an isomorphism over the smooth open off the prescribed boundary, so repetitions of the $t_i$ cause no problem. We use the form
\[
 \omega=\nu\wedge dt_1\wedge\cdots\wedge dt_m
\]
and the pullback of an ample bundle on the product before resolution. At the real place each $dt_i$ costs at most $\log T+O_m(1)$ by the logarithmic metric convention. At finite places it is regular at integral values. The poles of the fixed base form cost $O_{B_0,d,B}(\log P)+O_m(1)$ in total with coefficient independent of $m$. Indeed, multiply locally by equations for a fixed effective divisor on the base bounding its poles in the logarithmic canonical bundle, and use pullback of logarithmic differentials. The cost is bounded by the height of this divisor up to a constant. The constants from norms of the pullbacks may depend on $m$, but contribute only $O_m(1)$ for the fixed model.

Suppose that $t_1,\ldots,t_m$ all violate \eqref{lowerT}, with the primes of $\mathcal{S}$ omitted from the radical. At each finite place replace $dt_i$ by $d\log V(t_i)$ for those indices with a negative valuation of $V'(t_i)/V(t_i)$ there. The substituted form is logarithmically regular apart from the fixed base cost. Wedging with the base form kills all coefficient differentials, so the substitution multiplies the top form by the product of the corresponding values $V'(t_i)/V(t_i)$. The $2^m$ possible substitutions admit common good models outside a fixed finite set of places, so the associated local norm constants cost $O_m(1)$ in total. The total gain over all places of this substitution for index $i$ is exactly $\log\operatorname{den}(V^\prime(t_i)/V(t_i))$. In comparing this gain with the truncated counting function we write
\[
 B_*=\sum_i\sum_{\substack{\ell\mid V(t_i)\\\ell\notin\mathcal{S}}}\log\ell .
\]
Since each of the chosen integers violates the proposed inequality, we obtain from \eqref{metrics} the lower bound
\[
 h_{K+D}\geqslant B_*+m\xi\log P-O_{B_0,d,B}(\log P)-O_m(1).
\]
On the other hand, the support of the boundary gives the upper bound
\[
 N^{(1)}(D)\leqslant B_*+O_{B_0,d,B}(\log P)+O_m(1).
\]
In fact each bad prime is charged at most once for the whole tuple. Contact with the complement of the coefficient chart costs at most the height of a fixed supporting divisor, also once for all coordinates. Elsewhere the affine coefficients specialise regularly and the integral parameters can make contact only at a zero of some $V(t_i)$ modulo a prime. It is the cancellation of $B_*$ between these two estimates that enables us to allow a long range of multipliers.

All points of the product under consideration have height $O_{m,B_0,d,B}(\log P)$ for the big bundle. We first choose $m$ sufficiently large in terms of $\xi$ and the fixed coefficients of $\log P$ in the two error terms, and then take the loss in \eqref{voj} sufficiently small. The height inequality forces all $m$-tuples of violations, including repetitions, into a fixed proper closed subset for large $P$.

The image of this exceptional set in the product before resolution is proper, and by upper semicontinuity of fibre dimension the base points over which it contains an entire fibre belong to a proper closed subset. Off this subset a nonzero polynomial on the affine fibre of uniformly bounded degree vanishes on the Cartesian power, by using the finitely many defining equations on base charts. Interpolation in each variable therefore bounds the number of exceptional integers. Over the remaining proper closed subsets of the base we repeat the argument, with a new $m$ if necessary, thereby completing the induction.
\end{proof}

\begin{theorem}[Integral points in a narrow strip]\label{allstrip}
Assume $(V)$ and let $B$ and $\eta$, together with $\varepsilon$, be fixed positive real numbers. Suppose that $\max\{|\alpha|,|z|\}\leqslant 2$, that $1\leqslant R\leqslant P^B$ and that $R\Delta\leqslant P^{-\eta}$. Then all the points in \eqref{strip}, apart from $O_{B,\eta,\varepsilon}(P^\varepsilon)$ points, lie on $O_{B,\eta}(1)$ rational affine lines.
\end{theorem}
\begin{proof}
Let $d$ be the degree of the polynomial supplied by Lemma~\ref{bulk}. Since any line containing two distinct points of our set is rational, it suffices to show that each nonlinear irreducible component contributes only $O(P^\varepsilon)$ points. We apply Lemma~\ref{lem:curves} with loss $\varepsilon/3$ and consider a single group of points parametrised by integral polynomials $(V(t),N(t))$. Here $V$ is nonconstant and all parameters and coefficients are bounded by $P^{O(1)}$. The notation $N(t)$ for the second polynomial should cause no confusion with the length in Theorem~\ref{mainfrac}.

We write $V=c\prod_j F_j^{e_j}$, where the factors are distinct primitive irreducibles over $\mathbb{Z}$ and the constant is the content up to sign. Let $\mathcal{S}$ consist of all prime divisors of the content, the leading coefficients, the discriminants, the multiplicities and the pairwise resultants. Their product is $P^{O(1)}$ by the bounded degree and the elementary bound for the heights of factors. We can split the group into $O_\zeta(P^\zeta)$ parts, for arbitrarily small $\zeta>0$, on each of which the $\mathcal{S}$-part $B_j$ of $|F_j(t)|$ is fixed for every $j$. Indeed the number of integers at most $P^{C}$ supported on $\mathcal{S}$ is bounded, for any small fixed $\gamma>0$, by
\[
 P^{C\gamma}\prod_{\ell\in\mathcal{S}}(1-\ell^{-\gamma})^{-1}=P^{C\gamma+o(1)}.
\]
Here we have used the bound $\#\mathcal{S}=O(\log P/\log\log P)$ in estimating the product, and we may now take $\gamma$ sufficiently small in terms of the desired loss.

In each part we apply the argument with local balls in the proof of Lemma~\ref{lem:curves} to the polynomials $F_j/B_j$ at the primes of $\mathcal{S}$, intersecting the balls also with $\mathbb{Z}_\ell$. This splits the part into a further $P^{o(1)}$ groups on which the substitution $t=t_0+Uw$, with $t_0$ one of the parameters and $U$ a positive integer supported on $\mathcal{S}$, gives integral polynomials
\[
 G_j(w)=F_j(t_0+Uw)/B_j .
\]
The selected values of $w$ are all integers, and there are at most $O_d(1)^{\#\mathcal{S}}$ choices of the system of balls. The size bound follows also by taking $U$ dividing $\prod_j B_j$, since congruence modulo this product always suffices for the coefficient divisibilities. On the selected parameters $G_j(w)$ is prime to every prime in $\mathcal{S}$. Outside $\mathcal{S}$ the transformation has unit scale, so distinct factors have no common zero modulo such primes, the roots are simple and the $e_j$'s are units.

For ease of notation we again write $t$ for the parameter $w$ and $V$ and $N$ for the transformed polynomials. On putting $A=\prod_j G_j$ and $b=\deg A\geqslant 1$, we find that at every retained parameter one has
\begin{equation}\label{carrier}
 |A(t)|\ \mid\ \operatorname{den}(V'(t)/V(t)).
\end{equation}
In fact outside $\mathcal{S}$ a prime dividing $G_j(t)$ occurs with its full multiplicity in the denominator, by the logarithmic derivative of $V$. The primes in $\mathcal{S}$ do not divide the left hand side, and the divisibility persists under any further integral translation of $t$.
All sizes are still bounded by a fixed power of $P$.

We fix a small $\xi>0$ in terms of $d$ and $\eta$ and suppose that the number of points in the group exceeds a sufficiently large constant. For the purpose of interpolation we seek an interval of span $T\geqslant 1$ containing $d+1$ parameters separated from one another by at least $T P^{-\xi}$. We require also that, after translation by the left endpoint of this interval, none of these parameters be exceptional in Lemma~\ref{tspan}. We may increase $B$ by a fixed amount to allow for these integral translations. Starting with the whole set of parameters in the group, we translate its least member to zero and omit the bounded number of exceptions in Lemma~\ref{tspan}. If there are no $d+1$ separated parameters, a maximal separated set covers the remaining points by at most $d$ intervals of lengths at most $2TP^{-\xi}$. We repeat the argument with the parameters in whichever of these intervals contains the greatest number of them, taking their span as the new length. Since the original span is $P^{O(1)}$ and two distinct integers have distance at least one, the number of such steps is bounded. Thus, provided we started with sufficiently many points, we obtain the required separated parameters. Translation does not change the derivative at a corresponding point or the divisibility in \eqref{carrier}. By Lemma~\ref{tspan} and \eqref{carrier}, at the $d+1$ selected arguments we have
\[
 |A(t_i)|\leqslant T P^\xi R.
\]
For the error polynomial $E=N-\alpha V-z$ and the polynomial $A$, interpolation in $t/T$ at the separated points yields, for every coefficient, the bounds
\[
 |[t^j]E|\ll_d \Delta P^{d\xi}T^{-j},
 \qquad |[t^j]A|\ll_{d} R P^{(d+1)\xi}T^{1-j}.
\]
We also require an estimate for the coefficients of the integral polynomial of degree $b-1$ given by
\[
 B_1=A V'/V=\sum_j e_j G_j'\prod_{l\ne j}G_l .
\]
We claim that for each of its coefficients one has
\[
 |[t^j]B_1|\ll_{d} R P^{(d+1)\xi}T^{-j}.
\]
Indeed, the product of the coefficient norms of $G_j(Tx)$ is bounded by a constant depending only on $d$ times the norm of $A(Tx)$, by compactness after normalising the factors. The asserted estimate therefore follows on differentiating one of the rescaled factors and dividing by $T$.

In order to exploit the integrality of the coefficients we now form the polynomial
\begin{equation}\label{integralid}
 L=A N'-B_1 N=A E'-B_1 E-z B_1 .
\end{equation}
For $j\geqslant b$ the last term makes no contribution, and the preceding estimates bound the corresponding coefficient by
\[
 O_{d}\bigl(P^{(2d+1)\xi}R\Delta T^{-j}\bigr).
\]
Since we may arrange that $(2d+1)\xi<\eta$, each such integral coefficient has absolute value less than one for large $P$, and hence $\deg L<b$.

We deduce that $N=a_0 V+b_0$ for some rational constants $a_0$ and $b_0$. Indeed, if the degrees agree we may subtract a scalar multiple of $V$ from $N$ to cancel the leading terms, leaving $L$ unchanged. Any remaining polynomial of degree $j\geqslant 1$ different from $\deg V$ contributes a nonzero leading term of degree $b+j-1$, since the leading coefficient of $B_1$ is $\deg V$ times that of $A$. Our parametrisation would therefore have image in a line, contrary to our choice of a nonlinear component. This bounds the number of points in each group by a constant, so the conclusion follows on taking the losses in the successive subdivisions sufficiently small.
\end{proof}

\begin{proposition}[Structure in an interval]\label{lineprop}
Assume $(V)$, let $k\geqslant 2$ be a fixed integer, and let $B\geqslant 1$ and $0<\eta<1$, and also $\varepsilon>0$, be fixed real numbers. Suppose also that
$1\leqslant H\leqslant P^B$ and $HP\Delta\leqslant P^{-\eta}$, and that $\max\{|\alpha|,|z|\}\leqslant 2$. Consider a set of points
\begin{equation}\label{lineset}
 (v,n)\in\mathbb{Z}^2,\qquad v=hp^k,\quad 1\leqslant h\leqslant H,\quad P<p\leqslant 2P,\qquad
 |n-\alpha v-z|\leqslant\Delta
\end{equation}
with the primes $p$ pairwise distinct and $p\nmid h$. In the following estimates we allow the implied constants to depend also on $B$. Apart from $O_{k,\eta,\varepsilon}(P^\varepsilon)$ points, the set is covered by $O_{k,\eta,\varepsilon}(1)$ rational affine lines of slopes $a/q$ in lowest terms satisfying
\begin{equation}\label{slop}
 1\leqslant q\ll_k HP^k,\qquad
 |q\alpha-a|\ll_k \Delta P^{1-k+\varepsilon},\qquad
 q\ll_k H P^{1+\varepsilon}.
\end{equation}
\end{proposition}

\begin{proof}
Since the radical of the first coordinate is at most twice the product of the bounds for the multiplier and the prime parameter, we may apply Theorem~\ref{allstrip} with $R=2HP$, increasing the height exponent and decreasing $\eta$ slightly. For large $P$ the width of the strip ensures that a vertical line contributes at most one point.

Consider a line containing at least two of the points, and write its slope as $a/q$ in lowest terms. The first coordinates of its integral points lie in one residue class modulo $q$, with $q\ll_k HP^k$. We therefore write $v=v_0+qt$, where $v_0$ is the least first coordinate among our points on this line. At all but $O_k(1)$ of the distinct primes we have $p\nmid q$, whence $\operatorname{ord}_p(V'/V)=-k$ for this linear parametrisation. Apply the strengthened form of Lemma~\ref{tspan} with $\mathcal{S}$ the primes dividing $q$. At a chosen point with $p\nmid q$ the denominator $v/\gcd(v,q)$ contains $p^k$ and is divisible by every prime outside $\mathcal{S}$ dividing $v$. Its ratio to the radical outside $\mathcal{S}$ is therefore at least $P^{k-1}$. For more than a bounded number of points this gives parameter span $T\geqslant P^{k-1-\varepsilon}$. On combining this with the inequalities $qT\ll_k HP^k$ and $|q\alpha-a|T\leqslant 2\Delta$ we obtain \eqref{slop}, and all bounded contributions can be absorbed into $O(P^\varepsilon)$.
\end{proof}

\section{A mean square estimate and the proof of Theorem~\ref{mainfrac}}\label{sec:proofs}

For the proof of the theorem we require Proposition~\ref{lineprop} only in the case in which the multiplier is one. We shall combine this result with an estimate for the variance of the number of approximations obtained by dilating a variable point of the circle by powers of prime~numbers.

\begin{lemma}\label{lem:variance}
Let $k\geqslant 2$ and $H\geqslant 2$, let $M\geqslant H$ and $\beta\in\mathbb{R}$, and let $\mathcal{Y}$ consist of the primes in $(M,2M]$, with $J=\#\mathcal{Y}$. For each $\theta\in\mathbb{T}$ we define the counting function
\[
 A(\theta)=\#\{y\in\mathcal{Y}:\|\theta y^k+\beta\|<1/(2H)\}.
\]
Then with normalised Lebesgue measure on $\mathbb{T}$ one has
\[
 \int_{\mathbb{T}}\left|A(\theta)-J/H\right|^2\,\mathrm{d}\theta\ll J/H,\qquad
 \operatorname{meas}\{\theta:A(\theta)\leqslant J/(2H)\}\ll H/J
\]
for $J>0$, with implied constants uniform in $\beta$.
\end{lemma}

\begin{proof}
The indicator $f(u)$ of $\|u+\beta\|<1/(2H)$ has Fourier coefficient $1/H$ at zero and coefficients $c_j\ll 1/|j|$ for $j\ne 0$. The variance of an individual term $f(\theta y^k)$ is at most $1/H$, and for two distinct primes $y$ and $z$ we obtain from Parseval's identity the covariance
\[
 \sum_{r\in\mathbb{Z}\setminus\{0\}}c_{r z^k}\overline{c_{r y^k}}
 \ll (yz)^{-k},
\]
since $(y,z)=1$. Summing gives $O(J/H+J^2 M^{-2k})=O(J/H)$, and Chebyshev's inequality gives the second assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mainfrac}]
We put $t=1/(k+2)$ and fix $0<\delta<t$. When $N$ is sufficiently large in terms of these quantities we take
\[
 P=N^{(k+1)t},\qquad M=N^t/4,\qquad H=\lfloor N^{t-\delta}\rfloor.
\]
We choose fixed positive numbers $\eta$ and $\xi$ so small that $(\eta+\xi)(k+1)t<\delta$, and put
\[
 \Delta=P^{-1-\eta},\qquad
 R'=\min_{q\in\mathbb{N}}\bigl(q+P^{k+1+\eta}\|q\alpha\|\bigr).
\]
We first show that when $R'\geqslant P$, for every shift $\beta$ one has
\begin{equation}\label{eq:manyhits}
 \#\{N/4<n\leqslant N:\|\alpha n^k+\beta\|<1/H\}
 \gg_{k,\delta}\frac{N}{H(\log N)^2}.
\end{equation}

To establish this estimate we partition the circle into $\lceil 1/\Delta\rceil$ equal intervals. We first show that each interval contains at most $O_{k,\eta,\xi}(P^\xi)$ of the points $\theta_p=\{\alpha p^k\}$ for primes $P<p\leqslant 2P$, counted with multiplicity. To verify this, reduce $\alpha$ modulo one and apply Proposition~\ref{lineprop} with multiplier bound one and $z$ the negative of the interval's left endpoint. It remains to bound the points on a line of slope $a/q$ in lowest terms. If at least two primes occur, their $k$-th powers lie in a common residue class modulo $q$, and we have $q\ll_k P^k$. This class is a unit, since a prime dividing $q$ and one of the powers would divide the other. Thus the primes occupy $O_{k,\xi}(P^\xi)$ residue classes, by the bound $2k$ on the number of unit $k$-th roots of a unit modulo any prime power and the divisor bound. On writing $\rho=\alpha-a/q$ and subtracting the two relations defining membership in the strip, we find that any two of these primes satisfy
\[
 |\rho|\,|p^k-p'^k|\leqslant 2\Delta .
\]
Their span is $O_k(P/(1+P^k|\rho|/\Delta))$, by the mean value theorem and the trivial bound $P$. In each residue class there are consequently
\[
 O_k\left(1+\frac{P}{q(1+P^k|\rho|/\Delta)}\right)
 \ll_k 1+P/R'\ll 1
\]
primes, proving the asserted multiplicity bound.

For each prime under consideration we denote by $B_p$ the number of primes $y\in\mathcal{Y}$ with $\|\alpha(py)^k+\beta\|<1/H$. For every $\theta$ in the same interval as $\theta_p$ we have
\[
 |\theta-\theta_p|(2M)^k\leqslant\Delta(2M)^k=o(1/H).
\]
It follows that $B_p\geqslant A(\theta)$ throughout this interval, so any interval containing the image of a prime with $B_p\leqslant J/(2H)$ lies entirely in the exceptional set of Lemma~\ref{lem:variance}. Since each interval has length at least $\Delta/2$, the total number of such primes is
\[
 \ll_{k,\eta,\xi} P^\xi\Delta^{-1}H/J
 \ll_{k,\eta,\xi} P^{1+\eta+\xi}N^{-\delta}\log N
 =o(P/\log P).
\]
Here we have used the prime number theorem in the form $J\gg M/\log M$. It follows that $\gg P/\log P$ primes each give at least $J/(2H)$ suitable products, all distinct by unique factorisation and $2M<P$. Since these products all lie in $(N/4,N]$, we obtain \eqref{eq:manyhits} as claimed.

In the remaining case $R'<P$ we choose $q$ attaining the minimum, so that $q<P$ and $\|q\alpha\|<P^{-k-\eta}$, and hence
\[
 \|\alpha q^k\|\leqslant q^{k-1}\|q\alpha\|<P^{-1-\eta}.
\]
The same approximation supplies a whole family of solutions, since every $n=qj$ with $1\leqslant j\leqslant N/P$ satisfies
\[
 \|\alpha n^k\|\leqslant(N/P)^k P^{-1-\eta}
 =N^{-t}P^{-\eta}<1/H.
\]
Thus for every $\alpha$ there are $\gg N^t$ homogeneous solutions up to $N$, using \eqref{eq:manyhits} in the other case.

When $\alpha$ is irrational, we may take $N=Q$ along the denominators of its convergents. Since $P^{k+1+\eta}\geqslant N^k$, inequality \eqref{conv} gives $R'\geqslant N/2>P$ for large $N$, so that \eqref{eq:manyhits} yields solutions tending to infinity. Finally, if the irrationality exponent of $\alpha$ is at most $k+1$, then
\[
 \|q\alpha\|\gg_{\alpha,\eta}q^{-k-\eta/2}\qquad(q\geqslant 1).
\]
For every $q<P$ the second term defining $R'$ is then $\gg_{\alpha,\eta}P^{1+\eta/2}$. Thus $R'\geqslant P$ for every sufficiently large $N$, uniformly in the shift, and the theorem follows on taking $\delta<\varepsilon$.
\end{proof}

\subsection{Larger irrationality exponents}\label{sec:shiftmu}

For uniform estimates in the shift we use the gaps between power residues when the coefficient is close to a rational. For almost every shift we can determine the exact exponent, by combining this argument with an average over dilations of a density on the circle.

\begin{proposition}\label{prop:shiftmu}
Assume $(V)$, let $k\geqslant 2$ and, for a fixed irrational number $\alpha$, put $\mu=\mu(\alpha)$. If $\mu<\infty$, then for all real $\beta$ and all $\varepsilon>0$ one has
\begin{equation}\label{eq:uniformshift}
 \min_{1\leqslant n\leqslant N}\|\alpha n^k+\beta\|
 \ll_{\alpha,k,\varepsilon} N^{-\sigma+\varepsilon},\qquad
 \sigma=\min\left\{\frac1{k+2},\frac{3k}{4\mu-3}\right\}.
\end{equation}
In particular the exponent $1/(k+2)$ holds uniformly in $\beta$ up to $\mu=3(k+1)^2/4$. For Lebesgue almost every $\beta$ one has
\begin{equation}\label{eq:metricshift}
 \liminf_{N\to\infty}
 \frac{-\log\min_{1\leqslant n\leqslant N}\|\alpha n^k+\beta\|}{\log N}
 =\min\left\{1,\frac{k}{\mu-1}\right\},
\end{equation}
where the right hand side means zero for $\mu=\infty$.
\end{proposition}

\begin{proof}
We first give two estimates for the distances on either side of $-\beta$ to a point of
\[
 \left\{\frac{a r^k}{q}\bmod1:1\leqslant r\leqslant q,\ (r,q)=1\right\},
 \qquad (a,q)=1.
\]
Uniformly in $(a,q,\beta)$ both distances are
\begin{equation}\label{eq:powergap}
 \ll_{k,\xi} q^{-\gamma+\xi},\qquad \gamma=3/4,
\end{equation}
for any $\xi>0$. Indeed, the numerators form a coset of the subgroup of unit $k$-th powers. For index greater than one, this is precisely Norton's consequence of the Burgess bound \cite[(3.37)]{Norton}, divided by $q$, valid for arbitrary moduli. In index one it follows by inclusion-exclusion, since the count of units in an interval of length $L$ is $L\phi(q)/q+O(\tau(q))$, with $\phi$ Euler's totient and $\tau$ the divisor function.

For almost every $\beta$, \eqref{eq:powergap} holds with $\gamma=1$ along all reduced approximations satisfying $|q\alpha-a|<q^{-k}$, with an implied constant also depending on $\alpha$ and $\beta$. To prove this assertion we first observe that for a Dirichlet character $\chi$ modulo $q$ and $m\ne0$, on expanding the square and estimating the Ramanujan sum we have
\begin{align*}
 \left|\sum_{r\bmod q}^{*}\chi(r)e(mr/q)\right|^2
 &\leqslant\sum_{w\bmod q}^{*}\left|\sum_{r\bmod q}^{*}e(m(w-1)r/q)\right|\\
 &\leqslant \sum_{d\mid q}d\,\#\{w\bmod q:d\mid m(w-1)\}
 \leqslant q\tau(q)(m,q),
\end{align*}
where a star indicates summation over the units and the second inequality follows by inclusion-exclusion. The index of the power subgroup is at most $(2k)^{\omega(q)}$, where $\omega(q)$ counts distinct prime factors. Since each element of the coset has precisely this number of preimages under the scaled power map, character orthogonality on the quotient gives
\[
 \left|\sum_{r\bmod q}^{*} e(ma r^k/q)\right|^2
 \ll_{k,\zeta}q^{1+\zeta}(m,q)\qquad(\zeta>0).
\]
For $0<\xi<1$ we put $L=q^{-1+\xi}$ and consider, as $\beta$ varies, the number of units $r$ with $a r^k/q+\beta$ in $[0,L]$ modulo one. The mean of this number is $L\phi(q)$ and by Parseval's identity its variance is
\[
 \ll_{k,\zeta} q^{1+\zeta}\sum_{m\geqslant 1}(m,q)\min(L,1/m)^2
 \ll_{k,\zeta} q^{1+\zeta}\tau(q)L .
\]
For the last inequality we bound $(m,q)$ by $\sum_{d\mid(m,q)}d$ and sum over multiples of $d$. Taking $\zeta$ sufficiently small and applying Chebyshev's inequality, we find that the probability of there being no point is $O_{k,\xi}(q^{-\xi/2})$. The same estimate clearly holds for the interval $[-L,0]$. The relevant denominators are lacunary, since for two such approximations with $q<q'$ the cross determinant gives $1\leqslant q'q^{-k}+q(q')^{-k}$, hence $q'\geqslant q^k/2$ for large $q$. Borel--Cantelli, followed by a countable intersection over $\xi\downarrow0$, proves the metric assertion.

\smallskip
\noindent\emph{Averaging dilations on the circle.}
We now fix small positive numbers $0<\delta<1/(2(k+2))$ and $0<\eta<\delta/8$. For the metric assertion we take
\[
 M=N^\delta,\qquad P=N^{1-\delta}/4,\qquad
 \Delta=P^{-1-\eta},\qquad
 R'=\min_{q\in\mathbb{N}}\bigl(q+P^{k+1+\eta}\|q\alpha\|\bigr).
\]
Suppose first that $R'\geqslant P$. Since the argument bounding the multiplicities in the proof of Theorem~\ref{mainfrac} involves only the triple $(P,\Delta,R')$, it applies equally well here. Thus any arc of length $\Delta$ contains $O_{k,\eta}(P^\eta)$ points $\{\alpha p^k\}$ with primes $P<p\leqslant 2P$, by covering the arc with a bounded number of grid intervals.

Let $f$ be the probability density on $\mathbb{T}$ obtained by replacing each point by the uniform probability measure on the interval of length $\Delta$ centred there, and averaging over these primes. The prime number theorem and the multiplicity estimate give
\[
 \int_{\mathbb{T}}|f|^2\leqslant\sup f\ll_{k,\eta} P^{2\eta}\log P,
 \qquad |\widehat f(j)|\ll (|j|\Delta)^{-1}\quad(j\ne0).
\]
We now average the images of this probability measure under the maps $x\mapsto y^k x$ modulo one, over the $J_0\asymp M$ integers $M<y\leqslant 2M$. If we denote the resulting density by $g$, we then have
\[
 \widehat g(j)=\frac1{J_0}\sum_{M<y\leqslant 2M}\widehat f(jy^k).
\]
For $0<|j|\leqslant N^4$, Cauchy's inequality and the divisor bound yield
\begin{align*}
 \sum_{0<|j|\leqslant N^4}|\widehat g(j)|^2
 &\leqslant \frac1{J_0}\sum_{0<|j|\leqslant N^4}\sum_{M<y\leqslant 2M}|\widehat f(jy^k)|^2\\
 &\ll_{k,\eta} M^{-1}N^\eta\int_{\mathbb{T}}|f|^2
 \ll_{k,\eta} N^{-\delta/2}.
\end{align*}
Indeed each nonzero $j y^k$ here has size at most $N^{O_k(1)}$ and has at most $O_{k,\eta}(N^\eta)$ such representations. Since the sum of the squares of the remaining coefficients is $O(\Delta^{-2}N^{-4})$, a further application of Parseval's identity gives $\int_{\mathbb{T}}|g-1|^2\ll_{k,\eta}N^{-\delta/2}$. Outside a set of shifts of measure $O_{k,\eta}(N^{-\delta/2})$, the point $-\beta$ belongs to the support of $g$, so some product $py\leqslant N$ satisfies
\[
 \|\alpha (py)^k+\beta\|\leqslant (2M)^k\Delta
 \ll_k N^{-1+(k+1)\delta}.
\]
Along the dyadic $N$ for which $R'\geqslant P$, these exceptional measures are summable. Borel--Cantelli gives the stated bound eventually on this subsequence for almost every $\beta$.

\smallskip
\noindent\emph{The remaining real phase.}
Suppose now that $\mu<\infty$. For the uniform assertion use the scales of Theorem~\ref{mainfrac}, and for the metric assertion use the scales just chosen. When $R'\geqslant P$, \eqref{eq:manyhits} or the preceding paragraph applies respectively. Otherwise take a minimising $q<P$, let $a$ be the nearest numerator, and put $\rho=\alpha-a/q$. The fraction is reduced by minimality and $q|\rho|<P^{-k-\eta}$, so it is among the approximations just considered. Choose a residue $r$ by \eqref{eq:powergap} with
\[
 a r^k/q+\beta\equiv-\operatorname{sgn}(\rho)b\pmod1,
 \qquad 0\leqslant b\ll q^{-\gamma+\xi}.
\]
Along the progression $n\equiv r$ modulo $q$, the function $|\rho|n^k$ is increasing. Its increments, and its variation between either endpoint of $[0,N]$ and the nearest point of the progression in this interval, are at most
\[
 kq|\rho|N^{k-1}\ll P^{-k}N^{k-1}
 \ll_k \begin{cases}
 N^{-2/(k+2)}&\text{in the uniform case},\\
 N^{-1+k\delta}&\text{in the metric case}.
 \end{cases}
\]
If $b\leqslant|\rho|N^k$, some positive $n\leqslant N$ in the progression therefore works with this error bound. Otherwise the first point has error at most $b$, and since $|\rho|\gg_{\alpha,\xi}q^{-\mu-\xi}$, we have
\[
 q^{\mu-\gamma+2\xi}\gg N^k,\qquad
 b\ll N^{-k(\gamma-\xi)/(\mu-\gamma+2\xi)}.
\]
Taking $\gamma=3/4$ and $\delta$ and $\xi$ sufficiently small proves \eqref{eq:uniformshift}. For $\gamma=1$, the metric bounds hold at all sufficiently large dyadic $N$, hence for all large $N$ by monotonicity of the minimum. Taking a countable sequence of losses tending to zero proves the lower bound in \eqref{eq:metricshift}. For $\mu=\infty$ that lower bound is trivial.

\smallskip
\noindent\emph{Sharpness for almost every shift.}
For each $\zeta>0$ the sum over $n$ of the measures of $\|\alpha n^k+\beta\|<n^{-1-\zeta}$ converges. Borel--Cantelli and the exclusion of countably many exact shifts give the upper bound one in \eqref{eq:metricshift}. For the other upper bound take any $u$ with $1<u<\mu$, and infinitely many reduced approximations $|\alpha-a/q|<q^{-u}$ with denominators at least doubling. For each fixed $0<\xi<u-1$, almost every $\beta$ satisfies $\|q\beta\|\geqslant q^{-\xi}$ eventually on this subsequence, again by Borel--Cantelli. At $N=\lfloor(q^{u-1-\xi}/2)^{1/k}\rfloor$, all $1\leqslant n\leqslant N$ then satisfy
\[
 \|\alpha n^k+\beta\|\geqslant q^{-1}\|q\beta\|-q^{-u}N^k
 \geqslant \tfrac12 q^{-1-\xi}.
\]
Letting $u$ tend up to $\mu$ and $\xi$ down to zero along countable sequences gives the stated limitation.
\end{proof}

\begin{corollary}\label{cor:metricdim}
Assume $(V)$, let $k\geqslant 2$ and suppose that $\alpha$ is irrational with $\mu(\alpha)\leqslant k+1$. Write $w(\beta)$ for the liminf in \eqref{eq:metricshift}, with value $+\infty$ when $\alpha n^k+\beta$ is an integer for some $n\geqslant 1$. Then for the Hausdorff dimension of the exceptional set we have
\[
 \dim_{\mathrm{H}}\{\beta\in\mathbb{T}:w(\beta)\leqslant\sigma\}
 \leqslant \frac{k+2-1/\sigma}{k+1}
 \qquad\left(\frac1{k+2}\leqslant\sigma\leqslant 1\right).
\]
In particular the shifts attaining the guaranteed lower endpoint form a set of Hausdorff dimension zero.
\end{corollary}

\begin{proof}
Since the assertion is immediate for $\sigma=1$, we may fix $\sigma<s<1$. We put $L=N^{-s}$ and consider the shifts for which
\[
 \min_{1\leqslant n\leqslant N}\|\alpha n^k+\beta\|>L.
\]
Every shift with $w(\beta)\leqslant\sigma$ satisfies this for infinitely many dyadic $N$, by passing down to a dyadic scale with the slack between $\sigma$ and $s$.

We follow the proof of the metric assertion of Proposition~\ref{prop:shiftmu}, taking
\[
 \delta=\frac{1-s}{k+1}<\frac1{k+2},\qquad 0<\eta<\delta/8 .
\]
The calculation of the sum of squares of Fourier coefficients remains valid in this range, and for $R'\geqslant P$ it gives
\[
 \int_{\mathbb{T}}|g-1|^2\ll_{k,\eta}N^{-\delta+4\eta}.
\]
Indeed the contribution of the low frequencies is at most a constant times $M^{-1}N^\eta P^{2\eta}\log P$ and the tail is $O(\Delta^{-2}N^{-4})$. In estimating the support we now have
\[
 (2M)^k\Delta\ll_k N^{-s-(1-\delta)\eta}=o(L).
\]
Thus the entire $L/2$-neighbourhood of the shifts for which the bound fails, after reflection, misses the support of $g$. A maximal $L/2$-separated subset yields a cover by $O_{k,\eta}(N^{s-\delta+4\eta})$ arcs of length $2L$. Summing powers of these lengths over dyadic scales and sending $\eta$ to zero gives dimension at most $1-\delta/s$ for this part of the limsup.

When $R'<P$, keep the reduced approximation and $\rho$ from that proof. The progression increments and endpoint errors are
\[
 O_k(N^{-1+k\delta})=O_k(N^{-s-\delta})=o(L).
\]
On putting $b=\max(L,|\rho|N^k)$, we see that for each such shift the arc starting at $-\beta$ in direction $-\operatorname{sgn}(\rho)$ of length $b$ contains no point of the scaled power coset. In fact the drift along the progression for any such point either reaches its distance up to an error $o(L)$, or already at the first positive argument leaves an error at most $L$. We may therefore restrict our attention to the case $b<1$.

For any $\xi>0$, the variance calculation preceding the dilation argument, applied to an arc of length $b/2$, bounds the measure of starting points of empty arcs by $O_{k,\xi}(q^{-1+\xi}/b)$. After moving the starting point by at most $b/8$, the middle half of the shifted arc is still empty. Hence the shifts for which the bound fails admit a cover by
\[
 O_{k,\xi}(q^{-1+\xi}b^{-2})
\]
arcs of length $b$, by the same packing argument. Since $|\rho|\gg_{\alpha,\xi}q^{-k-1-\xi}$ and $b\geqslant |\rho|N^k$, we have
\[
 q\gg_{\alpha,\xi}(N^k/b)^{1/(k+1+\xi)}.
\]
Writing $\lambda=(1-\xi)/(k+1+\xi)$ for $0<\xi<1$, we find that for $0<t<1$ the sum of the $t$-th powers of the arc lengths is
\[
 \ll_{\alpha,k,\xi} N^{-k\lambda}b^{t-2+\lambda}
 \leqslant N^{-k\lambda+s(2-t-\lambda)},
\]
using $b\geqslant N^{-s}$. This is summable on dyadic scales when $t>2-\lambda(1+k/s)$. Letting $\xi$ decrease to zero gives dimension at most
\[
 \max\left(0,2-\frac{1+k/s}{k+1}\right)\leqslant 1-\frac{\delta}{s}.
\]
The result follows on letting $s$ decrease to $\sigma$.
\end{proof}

\begin{corollary}\label{metricdim}
Assume $(V)$ and fix an irrational number $\alpha$ and an integer $k\geqslant 2$. Then for almost every $\beta$ we have
\[
 \limsup_{n\to\infty}\frac{-\log\|\alpha n^k+\beta\|}{\log n}=1 .
\]
For $w>0$ the set of shifts $\beta\in\mathbb{T}$ for which $\|\alpha n^k+\beta\|<n^{-w}$ infinitely often has Hausdorff dimension $\min(1,1/w)$.
\end{corollary}
\begin{proof}
In the metric argument above we take $N$ along a sequence of convergent denominators $Q$ in which each term is at least twice its predecessor. For the stated choice of $\delta$ we have
$P^{k+1+\eta}\geqslant N^k$ for large $N$, whence $R'\geqslant N/2>P$ by \eqref{conv}. The exceptional measures remain summable and the approximations have $n=py\asymp N$. Taking countably many $\delta$ tending to zero gives the lower bound one, and the reverse inequality follows by Borel--Cantelli.

The upper bound for the dimension follows from the covering by intervals of radii $n^{-w}$. For the lower bound let $0<s<\min(1,1/w)$. Then the intervals with radii $n^{-ws}$ centred at the points $-\alpha n^k$ modulo one have a limsup of full measure, by the first assertion. The mass transference principle of Beresnevich and Velani \cite[Theorem~2]{BV} on each interval therefore gives dimension at least $s$ for the original limsup. Let $s$ increase to the stated bound.
\end{proof}

\section{The use of Hypothesis~$K^*$}\label{sec:sampling}\label{s:lemmas}

We begin by recalling a consequence of Selberg's construction of trigonometric minorants and the mean value estimate we shall use with it. In applying the first lemma we shall allow repetitions amongst the numbers $x_n$, since several pairs of integers may give rise to the same product.

\begin{lemma}\label{lem:minorant}
Let $x_1,\dots,x_N$ be real numbers, and let $\delta$ be a real number with $0<\delta\leqslant\frac12$ such that $\|x_n\|\geqslant\delta$ for $1\leqslant n\leqslant N$. Then with $J=\lceil\delta^{-1}\rceil$ one has
\[
\sum_{1\leqslant\ell\leqslant J}\Bigl|\sum_{n=1}^Ne(\ell x_n)\Bigr|\geqslant\frac{N}{6}.
\]
\end{lemma}

\begin{proof}
By a construction of Selberg (see \cite[Chapter~1]{Mon1994} or \cite{Vaa1985}) there is a real trigonometric polynomial $T(x)=\sum_{|\ell|\leqslant J}c_\ell e(\ell x)$ that nowhere exceeds the indicator function of the set of real numbers $x$ with $\|x\|<\delta$, and whose coefficients satisfy $c_0=2\delta-(J+1)^{-1}$ and $|c_\ell|\leqslant 2\delta+(J+1)^{-1}$ for $\ell\neq 0$. Since $\|x_n\|\geqslant\delta$ one has $T(x_n)\leqslant 0$ for each $n$, and so
\[
0\geqslant\sum_{n=1}^NT(x_n)=c_0N+\sum_{0<|\ell|\leqslant J}c_\ell\sum_{n=1}^Ne(\ell x_n).
\]
Since $J+1>\delta^{-1}$ one has $c_0>\delta$ and $|c_\ell|<3\delta$. The assertion now follows on pairing the terms with indices $\ell$ and $-\ell$, since their inner sums are complex conjugates.
\end{proof}

\begin{lemma}\label{lem:Kstar}
Assume weak Bombieri--Lang over $\mathbb{Q}$, and let $k\geqslant 3$. Then for every $\varepsilon>0$ and every $P\geqslant 1$ one has $M_k(P)\ll P^{k+\varepsilon}$, where the implied constant depends at most on~$k$ and~$\varepsilon$.
\end{lemma}

\begin{proof}
In \cite[Theorem~1.2]{DW2026} we obtained the bound $M_k(P)\ll P^{k+2/d}$ for every integer $d\geqslant 2$, so that we have only to take $d\geqslant 2/\varepsilon$.
\end{proof}

For $k=2$, Hypothesis~$K^*$ follows directly from the divisor estimate. In the equation $x_1^2-y_1^2=y_2^2-x_2^2$, the common value zero contributes $O(P^2)$ solutions, and for each of the $O(P^2)$ choices of $x_1$ and $y_1$ giving a nonzero value, factorisation gives $O_\varepsilon(P^\varepsilon)$ choices of $x_2$ and $y_2$.

\subsection{Mean values at a set of points}

Suppose that $N\asymp PM$ and $4PM\leqslant N$, let $H\geqslant 2$ be an integer and let $\mathcal{P}$ be a set of $\gg P/\log P$ primes in $(P,2P]$. Partition the unit interval into $\lceil M^k\rceil$ equal subintervals and write $m_I$ for the number of pairs $(h,p)$ with $1\leqslant h\leqslant H$ and $p\in\mathcal{P}$ for which $\{\alpha h p^k\}\in I$. Suppose that for every $\eta>0$ one has
\begin{equation}\label{samplecond}
 \sum_I m_I^{2k/(2k-1)}\ll_{\eta,k} HP N^\eta.
\end{equation}
Then for the sum $g$ defined below, Hypothesis~$K^*$ gives
\begin{equation}\label{samp}
 \sum_{h\leqslant H}\sum_{p\in\mathcal{P}}|g(\alpha hp^k)|\ll_{k,\eta}
 N^\eta M(HP)^{1-1/(2k)},\qquad
 g(z)=\sum_{M<y\leqslant 2M}e(zy^k).
\end{equation}
Indeed, the nonnegative trigonometric polynomial $G=|g|^{2k}$ has degree $O_k(M^k)$ and integral $O_{k,\eta}(M^{k+\eta})$ by orthogonality. The supremum on each interval is bounded by the average plus the integral of $|G'|$ there. The $L^1$ Bernstein inequality gives $\int|G'|\ll_k M^k\int G$, also obtained by differentiating a reproducing de la Vall\'ee Poussin kernel. Summing the bounds for the suprema over the intervals $I$, we obtain $\sum_I\sup_I|g|^{2k}\ll M^{2k+\eta}$. Thus \eqref{samp} follows from \eqref{samplecond} on applying H\"older's inequality to $\sum_I m_I\sup_I|g|$ and adjusting $\eta$.

When $H^{2k-1}\leqslant P N^{-\gamma}$ for fixed $\gamma>0$, \eqref{samp} is $o(PM/\log P)$ on taking $\eta$ small enough. The trigonometric minorant of Lemma~\ref{lem:minorant}, with radius $1/H$, then gives
\begin{equation}\label{hit}
 \|\alpha (py)^k+\beta\|<1/H
\end{equation}
for at least one pair in the stated ranges, for every shift $\beta$. Otherwise the sum over $h\leqslant H$ of the absolute values of the exponential sums over all pairs would be at least one sixth of their number. The shift multiplies the sum at frequency $h$ by $e(h\beta)$, so the triangle inequality would contradict \eqref{samp}. Since $py\asymp N$, the solutions so obtained tend to infinity together with~$N$.

\subsection{An elementary estimate}\label{sec:short}

\begin{theorem}\label{thm:elementary}
Under Hypothesis~$K^*$ alone, the bounds \eqref{hom} and \eqref{inh} hold for every $k\geqslant 2$ with the exponent $k/(4k^2-4k+3)$. The localised assertion with shift for irrationality exponent at most $k$ holds with the same change.
\end{theorem}

The range of the outer frequencies $hp^k$ may exceed the range $M^k$ of the inner monomials. We group the pairs of close frequencies according to a reduced approximation to $\alpha$, and then use cross multiplication to separate the prime ratios in each residue class. The following lemma records this separation in a form that we use three times.

\begin{lemma}\label{lem:ratios}
Let $k\geqslant 2$ and $P\geqslant 2$, let $r$ be a natural number, and let $h$ and $h'$ be natural numbers with $\gcd(h,r)=g$. Let $\mathcal{I}\subseteq[1/2,2]$ be an interval of length $\lambda$. Then for each $\eta>0$ the number of pairs of distinct primes $p$ and $p'$ in $(P,2P]$, both coprime to $r$, for which
\[
 hp^k\equiv h'p'^k\pmod r\qquad\text{and}\qquad p/p'\in\mathcal{I}
\]
is $O_{k,\eta}(r^\eta(1+g\lambda P^2/r))$. There are no such pairs unless $\gcd(h',r)=g$.
\end{lemma}

\begin{proof}
Since $p$ and $p'$ are units modulo $r$, the congruence gives $\gcd(h',r)=\gcd(hp^k,r)=g$. The integer $h/g$ is then a unit modulo $r/g$, and on dividing the congruence by $g$ we find that the residue $x$ of $p/p'$ modulo $r/g$ satisfies $x^k\equiv c$ modulo $r/g$, for a unit $c$ depending only on $h$ and $h'$. Modulo each prime power the congruence $y^k\equiv c$ has at most $2k$ solutions, by the structure of the unit group. By the Chinese remainder theorem and the divisor estimate, the residue $x$ therefore lies in one of $O_{k,\eta}(r^\eta)$ classes, with just one class when $r=g$.

Suppose that the pairs $(p_1,p_1')$ and $(p_2,p_2')$ are distinct and give the same class. Then $p_1p_2'\equiv p_2p_1'$ modulo $r/g$, and the reduced fractions $p_1/p_1'$ and $p_2/p_2'$ are distinct, so that
\[
 \left|\frac{p_1}{p_1'}-\frac{p_2}{p_2'}\right|
 =\frac{|p_1p_2'-p_2p_1'|}{p_1'p_2'}\geqslant\frac{r}{4gP^2}.
\]
Hence each class contains $O(1+g\lambda P^2/r)$ of the ratios in $\mathcal{I}$, and each ratio determines the pair of primes.
\end{proof}

\begin{lemma}\label{lem:weakcollision}
Let $k\geqslant 2$, suppose that $4PM\leqslant N\ll PM$, that $1\leqslant H<P$ and $M^k\geqslant HP$, and that
\[
 r+N^k\|r\alpha\|\geqslant HP \qquad(r\in\mathbb{N}).
\]
Write $C$ for the number of ordered pairs consisting of $(h,p)$ and $(h',p')$, with $h$ and $h'$ integers in $[1,H]$ and with $p$ and $p'$ primes in $(P,2P]$, for which
\[
 \|\alpha(hp^k-h'p'^k)\|\leqslant M^{-k}.
\]
Then for every $\varepsilon>0$ one has
\[
 C\ll_{k,\varepsilon}N^\varepsilon\left(HP+H^3P^kM^{-k}\right).
\]
\end{lemma}

\begin{proof}
On writing $d=hp^k-h'p'^k$, we see that $d=0$ only when $p=p'$ and $h=h'$, since $H<P$. The pairs with $d=0$ therefore contribute at most $O(HP)$ to $C$. For $d\ne0$ divide a nearest integer to $\alpha d$ by $d$ and reduce, obtaining a reduced fraction $b/r$ with $r>0$ satisfying
\begin{equation}\label{eq:weakapprox}
 r\mid d,\qquad r\ll_k HP^k,\qquad
 |r\alpha-b|\leqslant \frac{r}{|d|M^k}\leqslant M^{-k}.
\end{equation}
The number of such fractions with $R\leqslant r<2R$ is $O(1+R/M^k)$, since they lie in an interval of length $2/(RM^k)$ and have spacing at least $1/(4R^2)$.

We fix one such fraction and put $L=N^k|r\alpha-b|$, so that $r+L\geqslant HP$ by hypothesis. Consider first the pairs with $p=p'$, of which those with $p\mid r$ contribute $O_k(H^2)$, since $r$ has only $O_k(1)$ prime divisors exceeding $P$. When $p\nmid r$ one has $r\mid h-h'$ and $L\ll_k r/|h-h'|$ by \eqref{eq:weakapprox}. Since $0<|h-h'|<H$, this contradicts $r+L\geqslant HP$ for sufficiently large $P$, and the conclusion of the lemma is immediate for bounded $P$.

When $p\ne p'$ the conditions $r\mid d$ and $H<P$ imply that both primes are coprime to $r$, and we apply Lemma~\ref{lem:ratios} with $g=\gcd(h,r)$. Since $r$ is bounded by a fixed power of $N$, its factor $r^\eta$ may be replaced by $N^\eta$ on adjusting $\eta$. The ratios $p/p'$ lie in $[1/2,2]$, and when $L>0$ we obtain a further restriction from \eqref{eq:weakapprox}, namely
\[
 \left|h(p/p')^k-h'\right|\ll_k r/L .
\]
By the mean value theorem the ratios then lie in an interval of length $O_k(r/(hL))$.

When $r<HP/2$ we have $L\geqslant HP/2$, so that Lemma~\ref{lem:ratios} gives $O_{k,\eta}(N^\eta(1+P/H))$ pairs of primes for each choice of $h$ and $h'$, since $g\leqslant h$. There are $O(1)$ fractions in this entire range, by taking cross determinants and using $HP\leqslant M^k$. Summing over the $O(H^2)$ choices for $h$ and $h'$ shows that these pairs contribute $O_{k,\eta}(N^\eta HP)$ in all. For $r\geqslant HP/2$ we apply Lemma~\ref{lem:ratios} with the interval $[1/2,2]$ and sum over $h$ and $h'$, using the estimate
\[
 \sum_{h\leqslant H}\gcd(h,r)\leqslant\sum_{a\mid r}a\lfloor H/a\rfloor\ll_\eta H N^\eta .
\]
Thus any one of these fractions arises from $O_{k,\eta}(N^{2\eta}(H^2+H^2P^2/r))$ pairs. On each dyadic range $HP/2\leqslant R\ll_k HP^k$ the resulting contribution is
\[
 \ll_{k,\eta}N^{2\eta}(1+R/M^k)(H^2+H^2P^2/R)
 \ll_{k,\eta}N^{2\eta}(HP+H^3P^k/M^k),
\]
where $M^k\geqslant HP$ and $H<P$ were used. Summation and a sufficiently small choice of $\eta$ prove the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:elementary}]
We apply the preceding lemma with the choice of parameters
\[
 t=\frac{k}{4k^2-4k+3},\quad H=\lfloor N^{t-\delta}\rfloor,\quad
 P=N^{(2k-1)t},\quad M=N/(4P),
 \qquad 0<\delta<t .
\]
Then $HP\leqslant N^{2kt}=o(N)$ and $M^k\geqslant HP$ for large $N$, and
\[
 H^2P^{k-1}M^{-k}\ll_k N^{-2\delta}
\]
by $((2k-1)^2+2)t=k$. If the Diophantine hypothesis in Lemma~\ref{lem:weakcollision} fails, there is a natural number $r<HP\leqslant N$ for which
\[
 H\|\alpha r^k\|\leqslant H(HP)^kN^{-k}=o(1),
\]
since $(2k^2+1)t<k$, and hence we may take $n=r$ in the homogeneous problem.

In the remaining case Lemma~\ref{lem:weakcollision} gives $\sum_I m_I^2\ll_{k,\varepsilon}HPN^\varepsilon$ and hence \eqref{samplecond}. Since $H^{2k-1}/P\leqslant N^{-(2k-1)\delta}$, we obtain \eqref{hit} uniformly in $\beta$. In order to obtain infinitely many solutions of \eqref{inh} we take $N=Q$ along the convergent denominators of $\alpha$, so that the hypothesis holds by \eqref{conv}. When $\mu(\alpha)\leqslant k$ it holds for all sufficiently large $N$, by the estimate following \eqref{conv}, so that both assertions follow on taking $\delta<\varepsilon$.
\end{proof}

\section{A stronger result under weak Bombieri--Lang}\label{sec:weak}
We now prove the following improvement of Theorem~\ref{thm:elementary} by combining Hypothesis~$K^*$ with the uniform estimate for rational points on an open subset of a family in \cite[Proposition~2.1]{DW2026}.

\begin{theorem}\label{weak2}
Under weak Bombieri--Lang, the bounds \eqref{hom} and \eqref{inh} hold for $k\geqslant 3$ with exponent
\[
 \frac{1}{3k-1}.
\]
\end{theorem}

\subsection{Representations by sums of products}

We generalise the lifting construction of \cite[\S\S3--4]{DW2026} by lifting both the roots and their multipliers. An independent dilation in each pair allows us to place the exceptional set in the space of the products $h_i x_i^k$.

\begin{lemma}\label{lem:weightedlift}
Assume weak Bombieri--Lang over $\mathbb{Q}$, let $k\geqslant 3$ and $2\leqslant m\leqslant k$, and let $\eta>0$. There is a nonzero polynomial $R\in\mathbb{Q}[u_1,\ldots,u_m]$, depending only on $(k,m,\eta)$, such that uniformly for $P\geqslant 1$ and $1\leqslant H\leqslant P^k$, and for $n\in\mathbb{Q}$, one has
\[
 \#\left\{(\mathbf{x},\mathbf{h})\in\mathbb{Z}^{2m}:
 \begin{array}{c}
 1\leqslant |x_i|\leqslant 2P,\quad 1\leqslant |h_i|\leqslant H,\\
 u_i=h_i x_i^k,\quad \sum_{i=1}^m u_i=n,\quad R(\mathbf{u})\ne0
 \end{array}\right\}\ll_{k,\eta} H^{m-1}P^\eta .
\]
\end{lemma}

\begin{proof}
We may suppose that $P$ is large, since for bounded $P$ the assertion follows by counting all the tuples in question. Choose $d\geqslant 3$ with $(k+2)/d\leqslant\eta$ and put
\[
 e=\max(1,\lfloor d\log H/\log P\rfloor).
\]
Since $1\leqslant e\leqslant kd$, we may construct a polynomial for each of these finitely many values of $e$ and take their product at the end. The dimension of the ambient projective space and the degree of the hypersurface will be $D$ and $K$ respectively, where
\[
 D=md+e-2,\qquad K=kd+e,\qquad a=k-m.
\]
Take general integral forms $A_i$ and $B_i$ in $D$ variables $\mathbf{u}$, of respective degrees $d$ and $e$, and consider the family in $\mathbb{P}^D$ over the affine parameters $(\mathbf{c},\mathbf{b},n)$ given by
\begin{equation}\label{eq:weightedfamily}
 \sum_{i=1}^m(B_i(\mathbf{u})+b_iw^e)
                    (A_i(\mathbf{u})+c_iw^d)^k=nw^K .
\end{equation}
In $\mathbb{P}^{D-1}$ the common zero set of the $A_i$ is smooth of codimension $m$, meeting every intersection of the $B_i=0$ transversally. The hypersurface $\sum_i B_i A_i^k=0$ is smooth away from that common zero set, by Bertini applied with the $A_i$ fixed and the $B_i$ varying. These finitely many open conditions admit a common integral choice by Zariski density.

Restrict to $n\ne0$ and to a dense open of smooth affine fibres, which exists by generic smoothness applied to the graph projection from the chart $w=1$. At infinity the only singularities are at $w=A_1=\cdots=A_m=0$, of codimension $m$ in each fibre. The projective fibres $Y$ in this open are consequently geometrically integral and normal. Indeed, a repeated component or an intersection of distinct hypersurface components would give singular points in codimension at most one, and normality follows from Serre's criterion. The choice of $D$ ensures that $K-D-1=ad+1$, so that by adjunction $K_Y=\mathcal{O}_Y(ad+1)$.

We show that on a resolution $\pi:\widetilde Y\to Y$ the canonical bundle of $\widetilde Y$ admits a nonzero map from $\pi^*\mathcal{O}_Y(1)$. On the smooth locus of $Y$ we obtain such a map by multiplication by $(A_1+c_1 w^d)^a$, and it remains to show that this map extends across the exceptional divisors. Near any singular point, pass to local \'etale coordinates $z_i=A_i+c_iw^d$ in a projective chart, together with $w$, the coordinates $y_i=B_i+b_iw^e$ for those $i$ where $B_i$ vanishes, and additional smooth coordinates. For the remaining indices absorb the unit $B_i+b_iw^e$ into $z_i^k$ by taking an \'etale $k$-th root. Thus the equation is locally a cyclic cover of a smooth base $U$, namely
\[
 nw^K=F,\qquad F=\sum_{i\in J}y_i z_i^k+\sum_{i\notin J}z_i^k,
\]
where $J$ indexes the vanishing coefficients and the multiplier is a unit times $z_1^a$.

Write $A_{U,\Delta}(v)$ for log discrepancy at a divisorial valuation $v$ and $\lambda=1-1/K$. To calculate the log discrepancies we observe that blowing up the ideal $I=(z_1,\ldots,z_m)$ resolves the pair $(U,\{F=0\})$. Indeed, in the chart where $z_j$ dominates, the strict transform is obtained by setting the $j$th normalised coordinate to one. If $j\in J$, differentiation in $y_j$ gives one, whilst if $j$ lies outside $J$ some term besides the constant one must be nonzero, and differentiation in its normalised $z_i$ is nonzero. The strict transform is therefore smooth and transverse to the exceptional divisor $E$, and $F$ is reduced. The multiplicity on $E$ is $k$, and the discrepancy of the blowup over $U$ is $m-1$. Hence
\begin{equation}\label{eq:weightedlog}
 A_{U,\lambda\operatorname{div}(F)}(v)+a\,v(I)>0
\end{equation}
for every divisorial $v$ over $U$. In fact the left hand side is the log discrepancy for the pair on the blowup with strict transform coefficient $\lambda$ and exceptional coefficient $\lambda k-m+1-a=1-k/K$. The required positivity follows since both coefficients are strictly less than one and the boundary has simple normal crossings.

For a divisorial valuation $\nu$ over the cyclic cover with restriction $l v$ to $U$, the ramification formula gives
\[
 A_Y(\nu)=l A_{U,\lambda\operatorname{div}(F)}(v).
\]
Indeed $K_Y$ is locally the pullback of $K_U+\lambda\operatorname{div}(F)$, and after normalising the cover of a birational model realising $v$ the ramification coefficient at $\nu$ is $l-1$. For the discrepancy formula in this calculation see \cite[proof of Proposition~5.20]{KM}. Since $\nu(z_1)\geqslant l v(I)$, it now follows from \eqref{eq:weightedlog} that $A_Y(\nu)+\nu(z_1^a)>0$. The left hand side is an integer since $K_Y$ is Cartier, so the ordinary discrepancy plus the order of the multiplier is nonnegative. This proves the claimed extension and hence the bigness of $K_{\widetilde Y}$, since $\pi^*\mathcal{O}_Y(1)$ is big.

We can now apply \cite[Proposition~2.1]{DW2026} to the family \eqref{eq:weightedfamily}, observing that the chart $w=1$ is the graph with $n$ determined by $(\mathbf{c},\mathbf{b},\mathbf{u})$, dense in the dominating component. Thus there is a nonzero polynomial $g(\mathbf{c},\mathbf{b},\mathbf{u})$ whose nonvanishing allows $O_{k,\eta}(1)$ rational points in each fibre. Temporarily writing $\mathbf{v}$ for the auxiliary variables $\mathbf{u}$, take $G$ to be any nonzero coefficient in $\mathbf{v}$ of
\[
 g(\mathbf{x}-\mathbf{A}(\mathbf{v}),\mathbf{h}-\mathbf{B}(\mathbf{v}),\mathbf{v}).
\]
For $G(\mathbf{x},\mathbf{h})\ne0$ at least half the vectors in $\{1,\ldots,Q\}^D$, where $Q=\lfloor P^{1/d}\rfloor$, keep this polynomial nonzero for large $P$, by the polynomial bound on a grid. For boxes $|x_i|\leqslant CP$ and $|h_i|\leqslant CH$ with any fixed $C$, the translates $\mathbf{c}$ and $\mathbf{b}$ have respective sizes $O_{k,\eta,C}(P)$ and $O_{k,\eta,C}(\max(H,P^{e/d}))$. Counting by the translates, which together with $\mathbf{v}$ recover $\mathbf{x}$ and $\mathbf{h}$, gives
\[
 \ll_{k,\eta,C} P^m\max(H,P^{e/d})^m Q^{-D}
 \ll_{k,\eta,C} H^{m-1}P^\eta .
\]
Indeed when $H\geqslant P^{1/d}$ use $P^{e/d}\leqslant H<P^{(e+1)/d}$, and otherwise the power of $P$ on the left is at most $(m+1)/d$.

The polynomial $G$ may depend on $\mathbf{x}$ and $\mathbf{h}$ separately, whereas we need a condition on the products alone. To obtain such a condition we put $u_i=h_i x_i^k$ and expand
\[
 G((x_i/t_i)_i,(t_i^k h_i)_i)
  =\sum_{\mathbf{a}}\mathbf{t}^{\mathbf{a}}\mathbf{x}^{-\mathbf{a}}
             R_{\mathbf{a}}(\mathbf{u})
\]
as a Laurent polynomial, using the identity $x_i^p h_i^q=u_i^q x_i^{p-kq}$ to collect terms of a given weight $kq-p$. Choose a nonzero coefficient polynomial $R_{\mathbf{a}}$, an integer $J$ larger than the range of exponents of each $t_i$, and set $L=J!$. For
$R(\mathbf{u})=R_{\mathbf{a}}(L^k\mathbf{u})\ne0$, interpolation on $1\leqslant j_i\leqslant J$ gives a choice with
\[
 G((L x_i/j_i)_i,(j_i^k h_i)_i)\ne0.
\]
This follows from the expansion with $L\mathbf{x}$ in place of $\mathbf{x}$. Each transformation preserves integrality, is injective, enlarges both boxes by bounded factors, and replaces the prescribed value $n$ by $L^k n$. Summing the preceding count over the boundedly many choices proves the lemma.
\end{proof}

For odd degrees one can avoid rounding down $k/2$ by imposing two equations at once. Their columns occur in proportional pairs, so the complete intersection used in the proof needs a separate check at infinity.

\begin{lemma}\label{lem:tworow}
Assume weak Bombieri--Lang over $\mathbb{Q}$, let $k\geqslant 3$ and $m=2k$, and put $\gamma_{2j-1}=\gamma_{2j}=j$ for $1\leqslant j\leqslant k$. The conclusion of Lemma~\ref{lem:weightedlift} holds with the two prescribed values
\[
 \sum_i u_i=n,\qquad \sum_i \gamma_i u_i=n',
\]
and upper bound $O_{k,\eta}(H^{2k-2}P^\eta)$.
\end{lemma}

\begin{proof}
We begin as in the construction of the preceding lemma, now with $(2k+2)/d\leqslant\eta$, and with $K=kd+e$ and $D=2K-2$. For general integral forms $A_i$ and $B_i$ of respective degrees $d$ and $e$ in $D$ auxiliary variables take
\[
 F=\sum_i Y_i Z_i^k=nw^K,\qquad
 G=\sum_i\gamma_i Y_i Z_i^k=n'w^K,
\]
with $Z_i=A_i+c_i w^d$ and $Y_i=B_i+b_i w^e$.
In verifying that the general member of this projective family over $(\mathbf{b},\mathbf{c},n,n')$ is of general type, we may suppose that $n\ne0$ and that $a=n'/n$ is distinct from $1,\ldots,k$.

On the hyperplane $w=0$ call pair $j$ active if $A_{2j-1}$ or $A_{2j}$ is nonzero. The common zero locus of $F$ and $G$ there is smooth of codimension two wherever two or more pairs are active. Indeed, when the $A_i$ are fixed and general, at each such point evaluation in the coefficients of the $B_i$ surjects onto both equations, so the incidence variety is smooth of codimension two and generic smoothness gives the assertion. For the analysis of the remaining points we require that all intersections of the hypersurfaces $A_i=0$ and $B_i=0$ be transverse. On the locus with only pair $j$ active, the equation
$B_{2j-1}A_{2j-1}^k+B_{2j}A_{2j}^k=0$
is smooth and transverse to the equations $A_i=0$ for all inactive indices, together with any subcollection of the inactive $B_i=0$. This follows by Bertini, varying the two active $B_i$ on each of the finitely many smooth strata, and Zariski density again allows us to choose integral forms satisfying all these conditions simultaneously.

The locus at infinity with only one active pair has dimension at most $D-2k$, and the locus with none has dimension at most $D-1-2k$, so the entire intersection at infinity has dimension $D-3$ by the projective dimension theorem. Every projective fibre consequently has dimension $D-2$ and meets the affine chart, so the graph projection is dominant and generic smoothness gives smooth affine fibres over a dense open. On this open the projective complete intersection is regular in codimension one and hence normal by the Cohen--Macaulay property. It is geometrically integral, since distinct components would have to meet by the projective dimension theorem. Since the sum of the degrees of the two equations is $2K=D+2$, adjunction gives $\mathcal{O}(1)$ for the dualising bundle.

We verify that the singularities at infinity are canonical by reducing the calculation of discrepancies to that for a cyclic cover in Lemma~\ref{lem:weightedlift}. At a point with only pair $j$ active use the equation $F=nw^K$ to eliminate a local coordinate. By the stated transversality, the function $w$ and the inactive $Z_i$ and vanishing inactive $Y_i$ are independent local coordinates on this smooth hypersurface. Subtracting $j$ times the first equation from the second gives
\[
 \sum_{\gamma_i\ne j}(\gamma_i-j)Y_i Z_i^k=(n'-jn)w^K .
\]
On absorbing unit coefficients into the $Z_i$ by taking \'etale roots as before, we obtain the same local model with $2k-2$ root variables. The blowup calculation of \eqref{eq:weightedlog} requires no multiplier, since $\lambda k-(2k-2)+1<1$ for $\lambda=1-1/K$, and the integrality of the log discrepancies on the cover again gives the required canonicity.

At a point with no active pairs pass to \'etale coordinates as in Lemma~\ref{lem:weightedlift}. Write $z_i$ for the new root coordinates and $y_i$ for either an independent coordinate at a vanishing coefficient or the constant one, after absorbing units. Eliminating $w^K$ exhibits a cyclic cover, given by $nw^K=\sum_i y_i z_i^k$, over the normal hypersurface
\[
 U:\quad \sum_i(\gamma_i-a)y_i z_i^k=0 .
\]
Here normality follows from smoothness off the common zero locus of the $z_i$, of codimension $2k-1$ in $U$. The divisor $B$ of $\sum_i y_i z_i^k$ on $U$ is reduced. Indeed where two pairs are active the two equations have independent gradients, by differentiation in an active $y_i$ or in an active $z_i$ with unit coefficient in each pair. The locus where at most one pair is active has codimension at least two in $U$.

To show that $(U,\lambda B)$ has positive log discrepancies we blow up the ambient ideal of all $2k$ root coordinates and take the strict transform of $U$. As in Lemma~\ref{lem:weightedlift} this strict transform is smooth, with smooth exceptional divisor $E$, since every $\gamma_i-a$ is nonzero. By adjunction the discrepancy over $U$ is $2k-1-k$, and $B$ has order $k$ along $E$. The boundary on the strict transform for the discrepancy calculation is thus
\[
 \lambda B'+(1-k/K)E ,
\]
where $B'$ denotes the strict transform of $B$. In each blowup chart the equation for the strict transform of $U$ and the equation for $B'$ involve normalised coordinates, one of which equals one, and are independent of the exceptional parameter. With two or more active pairs in these coordinates the independence of the gradients persists, by homogeneity. With only pair $j$ active, eliminate an active coordinate using the equation of the strict transform of $U$. This is possible by differentiating in an active $y_i$, or, when both active coefficients are units, in the other normalised root coordinate of that pair. Up to a nonzero factor, the equation for $B'$ becomes
\[
 \sum_{\gamma_i\ne j}(\gamma_i-j)y_i \widetilde z_i^k=0
\]
in the $2k-2$ inactive normalised coordinates. Blowing up their common zero resolves this divisor, transversally to $E$, by the same chart calculation as in Lemma~\ref{lem:weightedlift}. The new exceptional coefficient is $\lambda k-(2k-2)+1<1$, so that all boundary coefficients are less than one and the log discrepancies are positive. By the ramification formula of Lemma~\ref{lem:weightedlift}, also valid over the normal Cartier hypersurface $U$, the cyclic cover has positive log discrepancies and hence canonical singularities, since the cover is Gorenstein.

The canonical bundle of a resolution therefore contains the pullback of $\mathcal{O}(1)$, so the fibres on the indicated open are of general type. Applying \cite[Proposition~2.1]{DW2026} on the affine graph chart as before, we find that the number of solutions outside the zero set of a fixed polynomial is at most
\[
 \ll_{k,\eta,C} P^{2k}\max(H,P^{e/d})^{2k} Q^{-D}
 \ll_{k,\eta,C} H^{2k-2} P^\eta ,
 \qquad Q=\lfloor P^{1/d}\rfloor .
\]
Indeed the loss is at most $P^{4/d}$ for $H\geqslant P^{1/d}$ and at most $P^{2k/d}$ otherwise. The independent dilations of Lemma~\ref{lem:weightedlift} multiply both prescribed values by the same $L^k$, so the exception polynomial again depends only on the products.
\end{proof}

\subsection{Collisions of prime powers with multipliers}

\begin{lemma}\label{lem:weightedcollision}
Assume weak Bombieri--Lang over $\mathbb{Q}$ and let $k\geqslant 3$. We take either of the choices of $t$ and $u$ given by
\[
 (t,u)=\left(\frac1{3k-1},\frac{2k-1}{3k-1}\right)
 \quad\text{or}\quad
 (t,u)=\left(\frac2{3k-2},\frac{2k-2}{3k-2}\right).
\]
For $0<\delta<t$ put $H=\lfloor N^{t-\delta}\rfloor$ and $P=N^{u-\delta}$, with $M=N/(4P)$, and suppose that $\alpha$ satisfies the condition
\begin{equation}\label{eq:fiberminor}
 r+N^k\|r\alpha\|\geqslant HP \qquad(r\in\mathbb{N}).
\end{equation}
Let $C$ count all ordered pairs consisting of $(h,p)$ and $(h',p')$, with $h$ and $h'$ integers in $[1,H]$ and with $p$ and $p'$ primes in $(P,2P]$, for which
\[
 \|\alpha(hp^k-h'p'^k)\|\leqslant M^{-k}.
\]
Then the number of these pairs satisfies $C\ll_{k,\varepsilon}HPN^\varepsilon$, uniformly in all $\alpha$ satisfying \eqref{eq:fiberminor}.
\end{lemma}

\begin{proof}
We may suppose that $N$ is large in terms of $k$ and $\delta$. The significance of the two choices of parameters is that on putting $W=HP^k/M^k$ we have
\[
 \frac{W H^{k-1}}{(HP)^{k/2}}=4^k H^{k/2}P^{3k/2}N^{-k}
 \ll_k N^{-2k\delta},
\]
since $t+3u=2$ in both cases. We shall distinguish two cases according to whether all the integral points $(v,b)$ lie on a line in the parallelogram
\[
 |v|\leqslant 2k^2H(2P)^k,\qquad |\alpha v-b|\leqslant 2k^2 M^{-k}.
\]
When these points are not collinear, there are $O_k(1+W)$ of them. Indeed their convex hull has area $O_k(W)$ and can be triangulated using all the points as vertices, with at least one triangle per point beyond the first two, each of area at least $1/2$.

Let $S$ be the set of signed product pairs $(u,u')=(hp^k,-h'p'^k)$ counted by $C$. We have $\#S=C$ since $H<P$ and the primes exceed $P$. For any $k$ pairs in $S$, add their signed entries first with weight one, then with weight $j$ for the two entries in the $j$th pair. Both sums are first coordinates of integral points in the parallelogram, by the triangle inequality. Applying Lemma~\ref{lem:tworow} for each pair of prescribed values and summing, we find that the number of tuples in $S^k$ outside its exceptional set is
\[
 \ll_{k,\eta} (1+W)^2H^{2k-2}P^\eta
 \ll_{k,\eta} (HP)^k P^\eta,
\]
using $H<P$ for the constant term. The number on the exception is $O_{k,\eta}(HP C^{k-1})$. Indeed any nonzero bounded-degree polynomial in a single pair has $O_{k,\eta}(HP)$ zeros on $S$ by the grid bound, since each axis has $O(HP)$ possible products. For a polynomial in several pairs we choose a nonzero coefficient in its expansion in the last pair, viewed as a polynomial in the remaining pairs. Where this coefficient vanishes we can apply induction and allow any of the $C$ choices for the last pair. Elsewhere we have the bound for a single pair for each fixed choice of the preceding pairs. Combining these estimates we find that $C^k\ll_{k,\eta}(HP)^kP^\eta+HP C^{k-1}$, which gives the required bound on taking $\eta$ sufficiently small.

Finally suppose that the integral points of the parallelogram are collinear. Since $H<P$, a zero difference occurs only for a diagonal pair, and there are $O(HP)$ such pairs. The parallelogram contains the origin, so if a nonzero difference occurs we may take the primitive generator $(r,a_0)$ with $1\leqslant r\leqslant 2k^2H(2P)^k$, and put $L=N^k|r\alpha-a_0|$. Every nonzero difference $v=hp^k-h'p'^k$ being counted satisfies
\[
 r\mid v,\qquad |v|L\leqslant rN^kM^{-k},\qquad r+L\geqslant HP.
\]
When $p=p'$ and $h\ne h'$, primes dividing $r$ cost $O_k(H^2)$, since there are $O_k(1)$ of them in this interval. Otherwise $r\mid h-h'$ and $L\ll_k r/|h-h'|$, contradicting the last inequality.

For $p\ne p'$ both primes are coprime to $r$, by $r\mid v$ and $H<P$, and we apply Lemma~\ref{lem:ratios} with $g=\gcd(h,r)$, replacing $r^\eta$ by $N^\eta$ as before. If $r\geqslant HP/2$, the interval $[1/2,2]$ gives $O_{k,\eta}(N^\eta(1+gP^2/r))$ pairs of primes for each choice of $h$ and $h'$, and hence $O_{k,\eta}(HPN^{2\eta})$ pairs on summation, since
\[
 \sum_{h\leqslant H}\gcd(h,r)\leqslant\sum_{a\mid r}a\lfloor H/a\rfloor\ll_\eta H N^\eta .
\]
If $r<HP/2$, then $L\geqslant HP/2$ and $|h(p/p')^k-h'|\ll_k r/L$. By the mean value theorem the ratios lie in an interval of length $O_k(r/(hL))$, so that Lemma~\ref{lem:ratios} gives $O_{k,\eta}(N^\eta(1+P/H))$ pairs of primes for each choice of $h$ and $h'$. Summing over $h$ and $h'$ and choosing $\eta$ sufficiently small proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{weak2}]
With the first choice of parameters in Lemma~\ref{lem:weightedcollision}, any two points in the same interval of the partition used in \S\ref{sec:sampling} give rise to a pair counted by $C$. Consequently, when \eqref{eq:fiberminor} holds, that lemma gives
\[
 \sum_I m_I^{2k/(2k-1)}\leqslant\sum_I m_I^2\ll_{k,\varepsilon}HPN^\varepsilon .
\]
Since this verifies \eqref{samplecond} and $H^{2k-1}/P\leqslant N^{-(2k-2)\delta}$, by Lemma~\ref{lem:Kstar} and the argument of \S\ref{sec:sampling} we obtain \eqref{hit} for every $\beta$. If \eqref{eq:fiberminor} fails, there is a natural number $r<HP<N$ with
\[
 H\|\alpha r^k\|\leqslant H(HP)^kN^{-k}=o(1),
\]
since $(2k^2+1)t<k$, and taking $n=r$ in this case completes the proof of the homogeneous estimate. For irrational $\alpha$ we take $N=Q$ along the convergent denominators of $\alpha$. Then \eqref{eq:fiberminor} holds by \eqref{conv}, and the products $py$ in \eqref{hit} exceed $N/4$. Thus the products obtained in this way are unbounded, giving the inhomogeneous assertion on taking $0<\delta<\varepsilon$.
\end{proof}

\subsection{Weyl sums with multipliers}\label{s:weyl}

When $k\geqslant 5$ write $\varsigma(k)=k^2-4k+7$ for odd $k$ and $\varsigma(k)=k^2-4k+8$ for even $k$. We recall the corresponding multiplier estimate of our companion paper, which is particularly useful for $k=5$, where the argument of \S\ref{s:unlocal} gives the exponent $1/12$.

The following lemma is the case $\varphi(x)=\alpha x^k$ of \cite[Theorem~9.1]{DWweyl}, whose proof uses weak Bombieri--Lang over $\mathbb{Q}$.

\begin{lemma}\label{lem:multipliers}
Assume weak Bombieri--Lang over $\mathbb{Q}$ and let $k\geqslant 5$. Let $\alpha$ be a real number and suppose that $a\in\mathbb{Z}$ and $q\in\mathbb{N}$ satisfy $(a,q)=1$ and $|\alpha-a/q|\leqslant q^{-2}$. Let $H\geqslant 1$ and $X\geqslant 1$ be real numbers, and put $\Xi_H=q^{-1}+X^{-1}+q(HX^k)^{-1}$. Then for every $\varepsilon>0$ one has
\[
\sum_{1\leqslant\ell\leqslant H}\Bigl|\sum_{1\leqslant x\leqslant X}e(\ell\alpha x^k)\Bigr|^{\varsigma(k)}\ll(HX)^{\varepsilon}HX^{\varsigma(k)}\,\Xi_H,
\]
where the implied constant depends at most on $k$ and $\varepsilon$.
\end{lemma}

\subsection{The exponent $3/49$ in degree six}\label{sec:local6}

The estimate with multipliers from two centred differences is especially useful in degree six. We use its full moment before passing to an individual Weyl bound, and use sampling in the gap between two ranges of rational approximation.

\begin{theorem}\label{th:local6}
Under weak Bombieri--Lang over $\mathbb{Q}$, the conclusions
\eqref{hom} and \eqref{inh} hold in degree six with exponent $3/49$. In particular this improves on the exponent $1/17$ given by Theorem~\ref{weak2}.
\end{theorem}

\begin{proof}
Write $k=6$ and $s=4$, and put $H=\lfloor N^\sigma\rfloor$, where $0<\sigma<3/49$ is sufficiently close to $3/49$. Choose $\eta>0$ small and $\tau>11\sigma$ sufficiently close to $11\sigma$ so that
\[
 2\tau+2\sigma<2-2\sigma-\eta<8s\sigma+\eta
 <\min(2,k(1-\tau)).
\]
To see that this choice is possible, note that the limiting restriction on $\sigma$ is $(11+32/6)\sigma<1$, which holds since $11+32/6=49/3$. With this choice of parameters we set $P=N^\tau$ and $M=N/(4P)$, with $T=N^{8s\sigma+\eta}$, and put
\[
 R_* = \min_{r\geqslant 1,\ r\in\mathbb{Z}}\left(r+HN^k\|r\alpha\|\right).
\]
We may suppose throughout that $N$ is sufficiently large, and in proving \eqref{inh} we restrict $N$ to the convergent denominators of $\alpha$. 

We begin with the range $R_*\geqslant T$ in which we can apply the estimate for Weyl sums with multipliers. Dirichlet approximation with $Q=2HN^k/T$ gives a reduced fraction $a/q$ with $q\leqslant Q$ and $|q\alpha-a|\leqslant 1/Q$. The definition of $R_*$ then gives $q\geqslant T-HN^k/Q=T/2$, and we also have $|\alpha-a/q|\leqslant q^{-2}$. Writing $S_h=\sum_{n\leqslant N}e(h\alpha n^k)$, for arbitrarily small $\xi>0$ we obtain from \cite[Proposition~12.1, (12.1)]{DWweyl} the bound
\[
 \sum_{h\leqslant H}|S_h|^{8s}
 \ll_\xi (HN)^\xi H N^{8s}
       (q^{-1}+N^{-2}+q/(HN^k))
 \ll_\xi (HN)^\xi HN^{8s}/T.
\]
On taking $\xi$ sufficiently small in terms of $\eta$ and recalling that $H^{8s}/T\leqslant N^{-\eta}$, we obtain $\sum_{h\leqslant H}|S_h|=o(N)$ by H\"older's inequality. By Lemma~\ref{lem:minorant} this gives a solution of $\|\alpha n^k+\beta\|<1/H$. For \eqref{inh} remove the at most one exact solution before applying the lemma, at cost $O(H)$ in this sum. The resulting solutions cannot remain bounded as $N$ grows.

At the other extreme, when $R_*\leqslant N^{2-2\sigma-\eta}$, we can estimate each of the Weyl sums separately. We take a minimising $r$ with nearest numerator $a$, so $(a,r)=1$, and write $L=N^k|r\alpha-a|$. For $1\leqslant h\leqslant H$ put $g_h=(h,r)$ and use the reduced approximation $c/b=(ha/g_h)/(r/g_h)$ to $h\alpha$, so that
\[
 b+N^k|bh\alpha-c|=(r+hL)/g_h\leqslant R_*.
\]
Vaughan's estimates in \cite[(2.8)--(2.9)]{BW} apply to any real frequency and coprime numerator and positive denominator, giving
\[
 |S_h|\ll_\xi N\left(\frac{g_h}{r+hL}\right)^{1/k}
                 + b^\xi R_*^{1/2}.
\]
For $0<\xi<\eta/4$ the second term is $o(N/H)$. If there is no such solution, with the same convention on exact solutions, then $\sum_{h\leqslant H}|S_h|\gg N$. On the other hand, summing over divisors of $r$ gives $\sum_{h\leqslant U}g_h^{1/k}\ll_\xi U N^\xi$ for $1\leqslant U\leqslant H$. Hence by summing over dyadic intervals we find that, for arbitrarily small $\xi>0$, one has
\[
 1\ll_\xi\sum_{h\leqslant H}\left(\frac{g_h}{r+hL}\right)^{1/k}
 \ll_\xi N^\xi H (r+HL)^{-1/k}.
\]
To sum the contributions of the intervals ending at $U$ we have used the inequality $U/(r+UL)^{1/k}\leqslant (U/H)^{1-1/k}H/(r+HL)^{1/k}$. On rescaling $\xi$, the last displayed estimate implies that
\[
 r\ll_\xi N^\xi H^k\quad\text{and}\quad L\ll_\xi N^\xi H^{k-1}.
\]
Thus $r<N$ and $H\|\alpha r^k\|\leqslant Hr^{k-1}LN^{-k}=o(1)$, a contradiction in the homogeneous case. For \eqref{inh} these bounds contradict
\eqref{conv} since $N$ is a convergent denominator. We shall use these same bounds for $r$ and $L$ in treating the localised problem with a shift in \S\ref{s:unlocal}.

In the remaining range $N^{2-2\sigma-\eta}<R_*<T$ we return to the sampling argument of \S\ref{sec:sampling}. We write $\alpha=a/r+\rho$ using a minimiser $r$ and a nearest numerator $a$, so that $(a,r)=1$ and $R_*=r+HN^kr|\rho|$. Since $r<T$ and $P$ is a fixed positive power of $N$, we lose only $O(1)$ primes on omitting the divisors of $r$ from $(P,2P]$. For a pair counted by $\sum_I m_I^2$ in \S\ref{sec:sampling}, put $d=hp^k-h'p'^k$. We have $\|\alpha d\|\leqslant M^{-k}$, so
\[
 \|ad/r\|\leqslant M^{-k}+|\rho d|\ll R_* M^{-k}/r=o(1/r).
\]
Thus $r\mid d$ and $|\rho d|\leqslant M^{-k}$, the latter since $|\rho d|=o(1)$. If $p=p'$ but $h\ne h'$, then $r\mid h-h'$ and $|\rho| N^k\ll 1/|h-h'|$, forcing $R_*\ll H$, which is impossible.

We now fix $h$ and $h'$ and consider the contribution from pairs of distinct primes, which are units modulo $r$. Their ratio $p/p'$ lies in an interval of length $O(Hr/R_*)$. Indeed the ratio is in $[1/2,2]$, and for $\rho\ne0$
\[
 |h(p/p')^k-h'|\ll 1/(N^k|\rho|).
\]
Use the mean value theorem and $\min(1,1/(N^k|\rho|))\ll Hr/R_*$, with the trivial bound for $\rho=0$. Since $(h,r)\leqslant H$ and $2\tau+2\sigma<2-2\sigma-\eta$, while $r<T$, Lemma~\ref{lem:ratios} therefore gives $O_\xi(N^\xi(1+H^2P^2/R_*))=O_\xi(N^\xi)$ pairs. Summing over the multipliers and including the diagonal pairs we conclude that $\sum_I m_I^2\ll_\xi HP+H^2 N^\xi\ll_\xi HP N^\xi$. This implies \eqref{samplecond}, and $P/H^{2k-1}$ grows as a positive power of $N$. The sampling estimate under Hypothesis~$K^*$ now gives \eqref{hit} for a product $py\asymp N$, completing the proof.
\end{proof}

In degree seven the same moment has $s=6$, so its $N^{-2}$ term limits this argument to $1/24$, weaker than Theorem~\ref{weak2}.

This proves Theorem~\ref{thm:local} in all degrees $k\geqslant 6$. Indeed, for $k=6$ we have just proved both assertions, and for $k\geqslant 7$ we appeal to Theorem~\ref{weak2}. We treat the case $k=5$ together with $k=3$ and $4$ in \S\ref{s:unlocal}.

\subsection{The dependence on the shift}\label{s:unlocal}

We complete the proof of Theorem~\ref{thm:local} in degrees three, four and five, and prove Corollary~\ref{rem:roth} in all degrees. The improvement for almost every shift comes from taking the mean square in $\beta$ before estimating the sums with multipliers.

Let $j=1$ or $2$, let $t$ be $\tau(k)$ or $\lambda(k)$ respectively, and put $H=\lfloor N^{t-\delta}\rfloor$, where $\delta>0$ is sufficiently small in terms of $k$ and $\varepsilon$. Given a list of $Z$ positive integers $n\leqslant N$, with repetitions allowed, denote by $S_h$ the sum of $e(h\alpha n^k)$ over this list. Consider the estimate
\begin{equation}\label{eq:smallj}
 \sum_{1\leqslant h\leqslant H}|S_h|^j\ll Z^jN^{-c}
\end{equation}
for some fixed $c>0$. When $j=1$, Lemma~\ref{lem:minorant} gives a member of the list with $\|\alpha n^k+\beta\|<1/H$, for every $\beta$ and all sufficiently large $N$. When $j=2$, the shifts for which there is no such member have measure $O(N^{-c})$ on $\mathbb{T}$. Indeed, for each such shift the nonconstant part of the Selberg minorant in the proof of that lemma, summed over the list, has absolute value at least $Z/H$. Its mean square is $O(H^{-2}\sum_{h\leqslant H}|S_h|^2)$ by Parseval's identity, which gives the assertion.

\smallskip
\noindent\emph{The three smallest degrees.}
For $3\leqslant k\leqslant 5$ take as our list the positive integers up to $N$, and write $D=2^{k-1}$ when $k=3$ or $4$, and $D=12$ when $k=5$, so that $t=j/D$. Put
\[
 R_*=\min_{r\in\mathbb{N}}\bigl(r+HN^k\|r\alpha\|\bigr).
\]
We first show that \eqref{eq:smallj} holds when $R_*\geqslant N/2$. Dirichlet's theorem supplies a reduced fraction $a/q$ with $q\leqslant 4HN^{k-1}$ and $|q\alpha-a|\leqslant(4HN^{k-1})^{-1}$, and our hypothesis ensures that $q\geqslant N/4$. For every $\xi>0$ we have
\begin{equation}\label{eq:classmult}
 \sum_{h\leqslant H}|S_h|^D\ll_{k,\xi} H N^{D-1+\xi}.
\end{equation}
For fifth powers we obtain this estimate at once from Lemma~\ref{lem:multipliers}, since $\Xi_H\ll N^{-1}$ with the above choice of $q$. For $k=3$ and $k=4$ we use the usual $k-1$ applications of Weyl differencing as in \cite[Lemma~2.4]{Vau1997}. The terms with a zero difference contribute $O_k(HN^{D-1})$, and on collecting the nonzero products of the differences with $k!h$ the remaining contribution is
\[
 \ll_{k,\xi} N^{D-k+\xi/2}
 \sum_{m\leqslant k!HN^{k-1}}\min(N,\|m\alpha\|^{-1})
 \ll_{k,\xi} HN^{D-1+\xi}.
\]
Here we have used the divisor bound and \cite[Lemma~2.2]{Vau1997}, as in the proof of \cite[Lemma~2.2]{DWweyl}. By H\"older's inequality the left side of \eqref{eq:smallj} is therefore $O(HN^{j-j/D+j\xi/D})$, which suffices on taking $\xi$ small enough.

For $3\leqslant k\leqslant 5$ this already gives \eqref{inh} with exponent $1/D$, by taking $j=1$ and letting $N$ run through the denominators of the convergents to $\alpha$, in view of \eqref{conv}. The omission of a possible exact solution costs at most $H$ in \eqref{eq:smallj}, so the solutions obtained are unbounded. To obtain \eqref{hom} for arbitrary $\alpha$, we may suppose that $R_*<N/2$, in which case a minimising $r$ satisfies
\[
 H\|\alpha r^k\|\leqslant Hr^{k-1}\|r\alpha\|<1.
\]
This completes the proof of Theorem~\ref{thm:local} in these degrees.

For the localised assertion with a shift we examine more closely the case $R_*<N/2$. Take a minimising $r$, let $a$ be the nearest integer to $r\alpha$ and put $L=N^k|r\alpha-a|$. As in the proof of Theorem~\ref{th:local6}, Vaughan's estimate in \cite[(2.8)--(2.9)]{BW} gives
\[
 \sum_{h\leqslant H}|S_h|^j
 \ll_{k,\xi} N^\xi H\bigl(N^j R_*^{-j/k}+N^{j/2}\bigr).
\]
Indeed, on each dyadic interval ending at $U\leqslant H$ we use $\sum_{h\leqslant U}(h,r)^{j/k}\ll_\xi U N^\xi$ and then sum the resulting geometric series, since $j/k<1$. Thus either \eqref{eq:smallj} holds with some $c>0$, or we have
\begin{equation}\label{eq:smallr}
 r+HL\leqslant N^{k/D-k\delta/(2j)}.
\end{equation}
In fact when the reverse strict inequality holds we save a factor $N^{\delta/2-\xi}$ in the first term, and the second term is smaller than $N^j$ by a fixed power of $N$.

\smallskip
\noindent\emph{The larger degrees.}
For $k\geqslant 6$, apart from the case $k=6$ and $j=1$ to be considered separately, we take the list of products $py$ used in \eqref{hit}, with $Z\gg PM/\log P$. When $j=1$ and $k\geqslant 7$ the proof of Theorem~\ref{weak2} gives \eqref{eq:smallj} unless $\mathcal{R}_N(\alpha)<HP$. When $j=2$ we take the second choice of parameters in Lemma~\ref{lem:weightedcollision}. Provided that $\mathcal{R}_N(\alpha)\geqslant HP$, the proof of \eqref{samp} now gives, for any $\xi>0$, the estimate
\begin{align*}
 \sum_{h\leqslant H}|S_h|^2
 &\ll P\sum_{h\leqslant H}\sum_{p\in\mathcal{P}}|g(\alpha hp^k)|^2\\
 &\ll_{k,\xi} P M^2 (HP)^{1-1/k}N^\xi .
\end{align*}
In the last estimate we have applied H\"older's inequality to the sum over the intervals $I$, observing that
\[
 \sum_I m_I\sup_I |g|^2
 \leqslant \left(\sum_I m_I^{k/(k-1)}\right)^{1-1/k}
 \left(\sum_I\sup_I |g|^{2k}\right)^{1/k}.
\]
The first sum on the right is at most $\sum_I m_I^2\ll HP N^\xi$ and the second is the same as in the proof of \eqref{samp}. On dividing by $Z^2$ we thus obtain a bound of order $N^{2\xi}(H^{k-1}/P)^{1/k}$. Since $H^{k-1}/P\leqslant N^{-(k-2)\delta}$, this proves \eqref{eq:smallj} on taking $\xi$ sufficiently small. In either case, when $\mathcal{R}_N(\alpha)<HP$ we have a reduced approximation satisfying
\begin{equation}\label{eq:medr}
 r+N^k|r\alpha-a|< HP\leqslant N^{2k/(3k-j)-2\delta}.
\end{equation}

There remains the case $k=6$ and $j=1$, in which we use the proof of Theorem~\ref{th:local6} with $\sigma=3/49-\delta$. Both the upper and intermediate ranges of $R_*$ give the required approximation for every shift. In the lower range, in the absence of such an approximation, we obtained
\[
 r+HN^6|r\alpha-a|\ll_\xi N^\xi H^6.
\]

\smallskip
\noindent\emph{The rational approximations.}
In all cases left for consideration the reduced fraction $a/r$ satisfies
\begin{equation}\label{eq:gapentry}
 r\leqslant N,\qquad N^{k-1}|r\alpha-a|\ll_k H^{-1},\qquad
 |r\alpha-a|<r^{-k}.
\end{equation}
For \eqref{eq:smallr} these inequalities follow from $k/D<1$ and $(k+1)k/D\leqslant k$. For \eqref{eq:medr} they follow from $2k+j\leqslant 3k-j$ and $2k(k+1)\leqslant k(3k-j)$, the factors involving $\delta$ taking care of equality. The bound for $k=6$ and $j=1$ suffices since $7\cdot6\cdot 3/49<6$.

We apply \eqref{eq:powergap} with $\gamma=3/4$ for every $\beta$, and with $\gamma=1$ for almost every $\beta$ in view of the last inequality in \eqref{eq:gapentry}. These two estimates for the gaps were established independently of $(V)$. As in the proof of Proposition~\ref{prop:shiftmu}, the variation along a residue class modulo $r$ from one term to the next is at most $kN^{k-1}|r\alpha-a|$. The argument there consequently gives
\[
 \min_{1\leqslant n\leqslant N}\|\alpha n^k+\beta\|
 \ll H^{-1}+N^{-k(\gamma-\xi)/(\mu-\gamma+2\xi)}
\]
for each sufficiently small $\xi>0$, uniformly in $\beta$ when $\gamma=3/4$. This completes the proof for $j=1$ on taking $\delta$ and $\xi$ sufficiently small. For $j=2$ we take $N$ through powers of two, so that the exceptional measures from \eqref{eq:smallj} are summable. Borel--Cantelli and the monotonicity of the minimum now give the almost everywhere assertion of Corollary~\ref{rem:roth}.

\section{Mean values with multipliers}\label{s:limits}

For $2\leqslant R\leqslant P$ denote by $\mathcal{A}(P,R)$ the set of natural numbers not exceeding $P$ all of whose prime divisors are at most $R$.

In \cite[Lemma~4.2]{Woo1993} the second application of H\"older's inequality leads to the number $U_s(P,H,R)$ of solutions of the equation
\[
 h_1x_1^k+\dots+h_sx_s^k=g_1y_1^k+\dots+g_sy_s^k
\]
with $1\leqslant h_i\leqslant H$ and $1\leqslant g_i\leqslant H$ and with $x_i$ and $y_i$ in $\mathcal{A}(P,R)$. We obtain a bound for this number by applying Lemma~\ref{lem:weightedlift} to a block of the summands. It is convenient to allow an arbitrary set $\mathcal{A}$ of integers in $[1,P]$, and we write $U_s(P,H;\mathcal{A})$ for the corresponding number of solutions, so that $U_s(P,H,R)=U_s(P,H;\mathcal{A}(P,R))$.

\begin{theorem}\label{thm:criticalmult}
Assume weak Bombieri--Lang over $\mathbb{Q}$, let $k\geqslant 3$ and $\min\{P,H\}\geqslant 1$, and let $\mathcal{A}$ be any subset of the positive integers up to $P$. By orthogonality we may express the number of solutions as the mean value
\[
 U_s(P,H;\mathcal{A})=\int_0^1\left|\sum_{1\leqslant h\leqslant H}
 \sum_{x\in\mathcal{A}}e(hx^k\theta)\right|^{2s}\,\mathrm{d}\theta.
\]
For integers $s\geqslant 1$ and $2\leqslant b\leqslant\min(k,2s)$ one has
\begin{equation}\label{eq:generalUmoment}
 U_s(P,H;\mathcal{A})\ll_{k,s,\varepsilon}
 P^\varepsilon\bigl((HP)^{b-1}+H^{2s-1}P^{\max(1,2s-b)}\bigr).
\end{equation}
In particular, one has
\[
 U_k(P,H;\mathcal{A})\ll_{k,\varepsilon} H^{2k-1}P^{k+\varepsilon}.
\]
For the full interval the bound \eqref{eq:generalUmoment} is sharp up to $P^\varepsilon$ with $b=k$ for every $s\geqslant k$. With $b=s+1$ it is sharp up to the same factor in each of the following cases.
\begin{itemize}
\item when $s\in\{1,2\}$ or $s=k-1$, with arbitrary $P$ and $H$,
\item when $2\leqslant s\leqslant k-1$ and $H\leqslant P^{1/(s-1)}$.
\end{itemize}
\end{theorem}

\begin{proof}
By orthogonality and positivity we can take the full interval and count solutions to
\[
 \sum_{i=1}^{2s}u_i=0,\quad u_i=h_i x_i^k,\quad
 1\leqslant x_i\leqslant P,\quad 1\leqslant |h_i|\leqslant H .
\]
We first consider the range $H\leqslant P^k$, in which Lemma~\ref{lem:weightedlift} supplies a polynomial $R$ in $b$ variables, independent of the value prescribed for the sum. If any block of $b$ products avoids the exceptional set $R=0$, we fix all the variables in the complementary block and apply that lemma with the resulting prescribed value. On summing over these variables and over the bounded number of choices of the block we obtain at most
\[
 \ll_{k,s,\eta}(HP)^{2s-b}H^{b-1}P^\eta
 =H^{2s-1}P^{2s-b+\eta}
\]
solutions. Otherwise the vector of products belongs to a fixed algebraic set of dimension at most $b-1$, since every $b$ coordinates satisfy a nonzero polynomial relation. Since each coordinate comes from a set of at most $2HP$ integers, there are $O_{k,s,\eta}((HP)^{b-1})$ product vectors by the elementary dimension bound on a grid. To see this bound, project each irreducible component onto a transcendence basis chosen from the coordinates. The projection has uniformly finite fibres on a dense open set, as one sees by clearing denominators in polynomial equations for the other coordinates and excluding the zeros of the leading coefficients. On the complement one applies the same argument by induction on the dimension. Each nonzero product has $O_{k,\eta}(P^\eta)$ representations by the divisor estimate, since $|u_i|\leqslant P^{2k}$, and this proves \eqref{eq:generalUmoment} upon choosing $\eta$ sufficiently small.

For $H>P^k$ fix the roots, taking $x_1$ largest, and let $g$ be their common gcd. The congruence $\sum_{i=2}^{2s}h_i x_i^k\equiv0$ modulo $x_1^k$ holds for the fraction $g^k/x_1^k$ of all residue vectors modulo $x_1^k$, by the size of the image of this homomorphism. Since $H>x_1^k$, this leaves $O_s(H^{2s-1}g^k/x_1^k)$ choices, as $h_1$ is determined. Writing $x_1=gu$ and summing gives
\[
 \ll_s H^{2s-1}\sum_{g\leqslant P}\sum_{u\leqslant P/g} u^{2s-1-k}
 \ll_{k,s,\varepsilon} H^{2s-1}P^{\max(1,2s-k)+\varepsilon}.
\]
Finally, diagonal solutions, solutions with all roots equal, and Cauchy's inequality on the possible sums give the lower bounds $(HP)^s$ and $H^{2s-1}P$, and also $H^{2s-1}P^{2s-k}$, respectively, up to constants. For the second bound one may apply Cauchy's inequality on the possible sums of $s$ multipliers. Comparison with the upper bound for each of the indicated choices of $b$ now gives the asserted sharpness.
\end{proof}

\subsection{Smaller moments and nondegenerate diagonal equations}

For a second range of moments, the useful geometric property is uniformity for the primitive solutions of a diagonal equation. A point of $\sum_i c_i x_i^k=0$ is called nondegenerate if no nonempty proper subsum vanishes.

\begin{lemma}\label{lem:manygeom}
Let $m\geqslant 3$ and $k>m(m-2)$, let $c_i\in\mathbb{C}^\times$, and let $Y$ be a positive-dimensional integral subvariety of
\[
 \sum_{i=1}^m c_i x_i^k=0\quad\text{in }\mathbb{P}^{m-1}
\]
containing a nondegenerate point. Under these hypotheses the variety $Y$ is of general type.
\end{lemma}

\begin{proof}
Let $X$ be a smooth projective model mapping birationally to $Y$, and pull the coordinates back to sections of the same line bundle. For these sections we put $F_i=c_i x_i^k$. We shall call a subset $A$ of the indices minimal if its $F_i$ are linearly dependent over $\mathbb{C}$ with every proper subset independent. We claim that the graph obtained by joining two indices whenever they belong to a common minimal subset is connected. Indeed, every linear relation is a sum of minimal relations, by repeatedly subtracting such a relation supported on the current support to eliminate a term. Hence the relation $\sum_i F_i=0$ holds separately on each connected component, so that the existence of a nondegenerate point forces the graph to be connected.

For each minimal $A$ remove the common divisorial part of the zeros of the $x_i$ with $i\in A$, obtaining sections $f_i$ of a line bundle $L_A$ with no common divisorial zero. Write $r+1=|A|$, so the $c_i f_i^k$ span a space of dimension $r$ and any $r$ form a basis. The corresponding rational maps given by $(f_i)_{i\in A}$ together recover all coordinate ratios on a dense open set by connectivity, so that their product map has image of dimension $\dim X$. In particular $\bigotimes_A L_A$ is big, by taking products of the defining sections and the Segre embedding. For $r=1$ the sections are proportional and $L_A$ is trivial, so that the positivity of $\dim X$ implies that at least one minimal subset has $r\geqslant 2$.

For a fixed minimal subset with $r\geqslant 2$ we write $L=L_A$ and $b=m-2$. We claim that the sections $c_i f_i^k$ of $L^k$ have jets of order $b$ of generic rank $r$. To check this in a local frame and coordinates, take $r$ independent sections and form the matrix of partial derivatives up to order $j$, with columns indexed by the sections. Its rank starts at one and increases strictly with $j$ until it is $r$. In fact, if the row spans at consecutive orders coincide over the field of meromorphic functions on a coordinate ball, the first span is stable under coordinate differentiation. Normalise a basis of this span to have an identity matrix on pivot columns. The derivative of each of these rows then has zero pivot columns and lies in the span, hence is zero. The row span therefore has a constant basis, so if its rank were less than $r$ the original sections would satisfy a nontrivial constant linear relation. This proves the claim since $b=m-2\geqslant r-1$ by the choice of $b$.

Let $J^b(L^k)$ denote the vector bundle of principal parts of order $b$. Wedging the $b$-jets of a basis gives a nonzero section of $\bigwedge^r J^b(L^k)$, independent of the basis up to scalar. At the generic point of a prime divisor we write $e_i=\operatorname{ord}(f_i)$ and choose the basis to include every section with $e_i>0$, since at least one $e_i$ is zero. The column for $f_i^k$ vanishes to order at least $ke_i-b\geqslant(k-b)e_i$ when $e_i>0$, so that the wedge vanishes along $(k-b)\sum_{i\in A}\operatorname{div}(f_i)$. Factoring this divisor and twisting by $L^{-kr}$ gives a nonzero morphism
\[
 L^{\,k-(r+1)b}\longrightarrow
 \bigwedge\nolimits^r J^b(L^k)\otimes L^{-kr}.
\]
The exponent on the left is positive by hypothesis. The target has a filtration with graded pieces built from tensor products of exterior powers of $\operatorname{Sym}^j\Omega_X^1$ for $0\leqslant j\leqslant b$. Indeed the successive kernels of the jet truncations are $L^k\otimes\operatorname{Sym}^j\Omega_X^1$, and the factors $L^k$ cancel in the twisted exterior power. Taking the first nonzero graded image and one nonzero summand gives an injection of this positive power of $L$ into a tensor power of $\Omega_X^1$, using symmetrisation and antisymmetrisation in characteristic zero. Its tensor degree is positive since $r\geqslant 2$ and the order-zero graded piece of the jet bundle has rank one.

Tensoring the injections over $A$ gives a big line bundle in a tensor power of $\Omega_X^1$, since $\bigotimes_A L_A$ is big and all additional factors have nonzero sections. By Campana and P\u{a}un \cite[Theorem~4.1, with empty divisor]{CP}, the canonical bundle $K_X$ is big.

\end{proof}

\begin{theorem}\label{thm:smallmoments}
Assume weak Bombieri--Lang over $\mathbb{Q}$ and suppose that the integers $s\geqslant 1$ and $k\geqslant 3$ satisfy $k>2s(2s-2)$. Then for every $\varepsilon>0$ one has
\[
 \int_0^1\left|\sum_{1\leqslant h\leqslant H}\sum_{x\in\mathcal{A}}e(hx^k\theta)\right|^{2s}
 \,\mathrm{d}\theta\ll_{k,\varepsilon} P^\varepsilon\bigl((HP)^s+H^{2s-1}P\bigr)
\]
for every subset $\mathcal{A}$ of the positive integers up to $P$. Both terms are necessary for the full~interval.
\end{theorem}

\begin{proof}
For $2\leqslant m\leqslant 2s$ and fixed nonzero rational $c_1,\ldots,c_m$, the number of nondegenerate rational projective points on $\sum c_i x_i^k=0$ is $O_k(1)$, uniformly in the coefficients. This is immediate for $m=2$ by taking the ratio of the coordinates, and for $m\geqslant 3$ we proceed by combining Lemma~\ref{lem:manygeom} with the uniform non-density result \cite[Lemma~2.2]{DW2026}. At each stage of the argument we retain only those irreducible components meeting the nondegenerate locus. Each positive-dimensional geometric component defined over $\mathbb{Q}$ is of general type and can be cut by a hypersurface of bounded degree containing its rational points but not the component. For a component not defined over $\mathbb{Q}$ take its intersection with a distinct conjugate instead. Each step lowers dimension, and B\'ezout bounds the number and degrees of the resulting components, so that after at most $m-1$ steps only boundedly many points remain. Consequently for fixed nonzero multipliers there are $O_k(1)$ nondegenerate solutions in primitive positive integral root tuples, without any restriction on their height.

For the range $H\geqslant P$ it will be convenient to allow zero multipliers as we shall take differences of solutions. We show by induction on $1\leqslant m\leqslant 2s$ that the equation
\begin{equation}\label{eq:smallsum}
 \sum_{i=1}^m h_i x_i^k=0,\qquad 1\leqslant x_i\leqslant P,\quad |h_i|\leqslant H
\end{equation}
has $O_{k,\varepsilon}(H^{m-1}P^{1+\varepsilon})$ integral solutions, including zero multipliers. When $m=1$ we must have $h_1=0$ and there are at most $P$ choices for $x_1$, as required. For the inductive step write $\mathbf{x}=g\mathbf{y}$ where $g$ is the common gcd and $\mathbf{y}$ is primitive, and put $X=P/g$. For fixed $\mathbf{y}$, cover the intersection of its multiplier hyperplane with $[-H,H]^m$ by $O_m((H/X)^{m-1})$ sets of diameter at most $X$. Subtracting one integral solution in each occupied set injects its multiplier vectors into the solutions with $|h_i|\leqslant X$.

Summed over the primitive tuples $\mathbf{y}$ up to $X$, the latter count is $O_{k,\varepsilon}(X^{m+\varepsilon/2})$. Nondegenerate solutions use nonzero multipliers and contribute $O_k(X^m)$ by the uniform primitive bound. All other solutions split into two shorter zero sums, and on dropping the primitivity condition we can apply induction to the two blocks with both size parameters $X$, splitting the loss $\varepsilon/2$ between them. Thus \eqref{eq:smallsum} has at most
\[
 O_{k,\varepsilon}\left(\sum_{g\leqslant P}(H/X)^{m-1}X^{m+\varepsilon/2}\right)
 \ll_{k,\varepsilon}H^{m-1}P^{1+\varepsilon}
\]
solutions, as claimed.

In the range $H\leqslant P$ we now require $1\leqslant |h_i|\leqslant H$ and show by a second induction on $m$ that under this restriction there are $O_{k,\varepsilon}((HP)^{m/2}P^\varepsilon)$ solutions. For $m=1$ there are no solutions, and for $m\geqslant 2$ the degenerate solutions may again be estimated by applying the induction hypothesis to two shorter zero sums. For nondegenerate tuples with $g\leqslant P/H$, the primitive bound yields at most $O_k((P/H)H^m)$ choices. For $g>P/H$ we may drop primitivity and use the preceding estimate at $X=P/g<H$, obtaining
\[
 \ll_{k,\varepsilon}\sum_{P/H<g\leqslant P}H^{m-1}(P/g)^{1+\varepsilon}
 \ll_{k,\varepsilon}H^{m-1}P^{1+\varepsilon}.
\]
Since $H^{m-1}P\leqslant(HP)^{m/2}$ when $m\geqslant 2$, this completes the induction, and the moment bound follows on applying orthogonality with $m=2s$. For the full interval the diagonal solutions supply a lower bound of order $(HP)^s$. Taking all roots equal and using Cauchy's inequality for the number of representations of a sum of $s$ multipliers gives the other lower bound.
\end{proof}

\subsection{Large multiplier ranges under the truncated height inequality}
In this range we use the following simpler application of $(V)$, which avoids the use of families of curves.

\begin{lemma}\label{packsmall}
Assume $(V)$, and let $B$ and $\eta$ be fixed positive numbers. Then for every real $\xi$ and every $P\geqslant 2$ there are $O_{B,\eta}(1)$ distinct reduced fractions $u/v$ satisfying
\[
 1\leqslant v\leqslant P^B,\qquad \operatorname{rad}(v)|v\xi-u|\leqslant P^{-\eta}.
\]
\end{lemma}

\begin{proof}
This is \cite[Lemma~14.2]{DWweyl}, where the proof uses $(V)$ on a blowup of a product of projective lines.
\end{proof}

\begin{theorem}\label{thm:largemoments}
Assume the truncated height inequality of \cite[Theorem~A]{OAI2026}. For all integers $s\geqslant 1$ and $k\geqslant 3$, and for $H\geqslant P\geqslant 1$ and $\mathcal{A}$ as before, one has
\[
 \int_0^1\left|\sum_{1\leqslant h\leqslant H}\sum_{x\in\mathcal{A}}e(hx^k\theta)\right|^{2s}
 \,\mathrm{d}\theta\ll_{k,s,\varepsilon}
 H^{2s-1}P^{\max(1,2s-k)+\varepsilon}.
\]
This is sharp up to $P^\varepsilon$ for the full interval.
\end{theorem}

\begin{proof}
By orthogonality and positivity it suffices to prove the estimate when $\mathcal{A}$ consists of all positive integers up to $P$. We fix a small positive number $\eta$ and begin with the range $H\geqslant P^{1+2\eta}$. For an integer $b$ with $2b\eta\geqslant 2$, we put $J=\lceil 4bH\rceil$ and introduce the trigonometric polynomial
\[
 K(t)=J^{1-2b}\left|\sum_{j=1}^J e(jt)\right|^{2b}.
\]
Its coefficients are nonnegative and bounded below by a positive constant depending only on $b$ for frequencies of absolute value at most $H$. Indeed the coefficients of the normalised square are triangular, and in their $b$-fold convolution we may restrict the first $b-1$ frequencies to absolute value at most $J/(4b)$. Moreover $K(t)\ll_b H(1+H\|t\|)^{-2b}$. By expansion and positivity the moment in the theorem is bounded up to a constant by $\int_0^1(\sum_{x\leqslant P}K(\theta x^k))^{2s}\,\mathrm{d}\theta$.

On a dyadic block $X\leqslant x<2X$ first retain only terms with $\|\theta x^k\|\leqslant P^\eta/H$. For fixed $\theta$, the reduced fractions $a/q$ obtained by dividing the nearest integers by $x^k$ satisfy
\[
 \operatorname{rad}(q)\,|q\theta-a|
 \leqslant x\,P^\eta/H\leqslant P^{-\eta}.
\]
By Lemma~\ref{packsmall} there are $O_{k,\eta}(1)$ such fractions, since $q\leqslant P^k$. For each $q$ let $d$ be the least positive integer with $q\mid d^k$, so $q\mid x^k$ precisely when $d\mid x$. At most $O(X/d)$ terms correspond to this fraction, and they require $|\theta-a/q|\leqslant P^\eta/(HX^k)$. Thus, grouping before raising to the power $2s$, their total contribution to the integral on this block is at most
\[
 \ll_{k,s,\eta}
 H^{2s-1}P^\eta X^{2s-k}
 \sum_{d\leqslant 2X}d^{-2s}\sum_{q\mid d^k}q
 \ll_{k,s,\eta}
 H^{2s-1}P^{2\eta}X^{\max(1,2s-k)} .
\]
Here each denominator allows $O(q)$ numerators, and we used the divisor bound with a sufficiently small loss.

For the discarded terms one needs decay also when $H$ is arbitrarily large. Their sum is $O_b(PH P^{-2b\eta})=O_b(H/P)$, and its first integral is $O_b(P)$ by periodicity and the constant coefficient bound. Their $2s$-th moment is consequently $O_{b,s}(H^{2s-1}P)$, which suffices since we lose only logarithmic factors on summing over the dyadic blocks by H\"older's inequality. Finally for $P\leqslant H<P^{1+2\eta}$ use monotonicity of the original moment in $H$ by orthogonality, enlarging $H$ to $P^{1+2\eta}$ at a cost of at most a factor $P^{2\eta(2s-1)}$ in the upper bound. We can absorb this additional factor into $P^\varepsilon$ on choosing $\eta$ sufficiently small in terms of $s$ and $\varepsilon$. The lower bounds follow by taking all roots equal, and by Cauchy's inequality on all possible values of the sums.
\end{proof}

\subsection{Smooth sums and the limits of two mean value arguments}\label{s:smooth}

We record first the pointwise consequence of Hypothesis~$K^*$ for the smooth Weyl sum
\[
 f(\beta;P,R)=\sum_{x\in\mathcal{A}(P,R)} e(\beta x^k).
\]
This illustrates the difference between estimating one frequency at a time and using the distribution of the frequencies in \S\ref{sec:sampling}.

\begin{lemma}\label{lem:smooth}
Assume weak Bombieri--Lang over $\mathbb{Q}$, let $k\geqslant 3$, and suppose that $\tfrac12<\lambda<1$ and $\varepsilon>0$. Let $R=P^\eta\geqslant 2$, where $\eta>0$ is sufficiently small in terms of $(k,\lambda,\varepsilon)$. Suppose that $q>P^\lambda R$ whenever $(a,q)=1$ and $q\geqslant 1$, and $|q\beta-a|\leqslant P^{\lambda-k}$. Then
\[
 f(\beta;P,R)\ll_{k,\lambda,\eta,\varepsilon} P^{1-(1-\lambda)/(2k)+\varepsilon}.
\]
\end{lemma}
\begin{proof}
Since restriction to smooth variables can only decrease the number of solutions counted by $M_k(P)$, Lemma~\ref{lem:Kstar} shows that $\Delta_k=0$ is permissible in the notation of \cite[\S2]{Woo1995}. Taking $s=t=w=k$ in \cite[Theorem~4.2]{Woo1995}, we therefore obtain
\[
 f(\beta;P,R)\ll P^\varepsilon
 \bigl(P^\lambda+P^{1-(1-\lambda)/(2k)}+P^{1-\lambda/(2k)}\bigr).
\]
The middle term dominates throughout the stated range of $\lambda$, giving the desired estimate.
\end{proof}

As $\lambda$ decreases to $1/2$, the saving in this lemma tends to $1/(4k)$. By comparison, Theorem~\ref{thm:elementary} gives an exponent larger than $1/(4k)$ and, for even $k$, larger also than $k/(4k^2-2)$. We examine next the restrictions that arise in applying the mean values of the present section to this question.

For $R=P^\eta$ with $0<\eta\leqslant 1$ fixed, the estimate $U_k(P,H,R)\ll H^{2k-1}P^{k+\varepsilon}$ of Theorem~\ref{thm:criticalmult} is best possible up to the factor $P^\varepsilon$. Indeed, the sums on either side of the equation defining $U_k$ take at most $kHP^k$ values, so that Cauchy's inequality gives
\[
 U_k(P,H,R)\geqslant\frac{(\lfloor H\rfloor\,\#\mathcal{A}(P,R))^{2k}}{kHP^k}.
\]
Put $m=\lceil1/\eta\rceil$ and $Y=P^{1/m}\leqslant R$. By the prime number theorem the products of $m$ distinct primes from $(Y/2,Y]$ give $\gg_\eta P(\log P)^{-m}$ distinct members of $\mathcal{A}(P,R)$. Thus
\[
 U_k(P,H,R)\gg_{k,\eta}H^{2k-1}P^k(\log P)^{-2km}.
\]

Even with this estimate the argument of \cite[\S4]{Woo1993} with $s=k$ gives only the exponent $k/(4k^2-1)$. This is the case $\Delta_k=0$ of the exponent $(k-2\Delta_s)/(4s^2-1)$ arising in the proof of \cite[Theorem~7.2]{VW2000}. Hypothesis~$K^*$, together with H\"older's inequality when $s<k$ and the trivial bound when $s>k$, gives $\Delta_s=\max\{k-s,0\}$. With these values $s=k$ is the best choice. For $1\leqslant s<k$ one has
\[
\frac{k}{4k^2-1}-\frac{2s-k}{4s^2-1}=\frac{2(k-s)\bigl(2k(k-s)-1\bigr)}{(4k^2-1)(4s^2-1)}>0,
\]
and for $s>k$ the numerator is $k$ whilst the denominator is larger. Theorem~\ref{thm:elementary} gives a larger exponent by counting close pairs of frequencies.

A different obstruction occurs in \cite[\S5]{Woo1993} when $k$ is even. Put $s=k/2$, let $H$ be a natural number with $1\leqslant H\leqslant N$, and define $P$ and $M$ by
\[
(2P)^{2k-1}=N^kH\quad\text{and}\quad M^{2k-1}=N^{k-1}H^{-1},
\]
so that $2PM=N$ and $(2P)^{k-1}=HM^k$. Put
\[
 T(\alpha)=\sum_{1\leqslant h\leqslant H}\Bigl|\sum_{P<p\leqslant 2P}\sum_{1\leqslant x\leqslant M}e\bigl(\alpha h(px)^k\bigr)\Bigr|,
\]
where $p$ runs over primes. In the range of application of \cite[Lemma~5.1]{Woo1993} the proof of that lemma, using \cite[\S2]{Tha1982} with all the variables $x$ up to $M$, gives
\[
 |T(\alpha)|^{2k}\ll N^\varepsilon H^{k+1}P^{2k-1}M^k V_k(M,H).
\]
Here $V_k(M,H)$ denotes the number of solutions of
\[
 h_1(x_1^k-y_1^k)+\dots+h_k(x_k^k-y_k^k)=0
\]
in natural numbers $h_i\leqslant H$ and $\max\{x_i,y_i\}\leqslant M$. Writing $g(\theta)=\sum_{1\leqslant x\leqslant M}e(\theta x^k)$, we obtain by orthogonality and H\"older's inequality
\begin{equation}\label{VHolder}
\begin{aligned}
 V_k(M,H)&=\int_0^1\Bigl(\sum_{1\leqslant h\leqslant H}|g(h\theta)|^2\Bigr)^k\,\mathrm{d}\theta\\
 &\leqslant H^{k-1}\sum_{1\leqslant h\leqslant H}\int_0^1 |g(h\theta)|^{2k}\,\mathrm{d}\theta
 =H^k M_k(M).
\end{aligned}
\end{equation}
Each $h$ is integral, so the final equality follows by periodicity. The diagonal solutions $x_i=y_i$ give $V_k(M,H)\geqslant H^k\lfloor M\rfloor^k$. Thus \eqref{VHolder} is sharp up to $M^\varepsilon$ under Hypothesis~$K^*$. On applying that hypothesis to \eqref{VHolder}, we obtain
\[
 |T(\alpha)|^{2k}\ll N^{2k+2\varepsilon}H^{2k+1}/P,\qquad
 H^{2k+1}/P=2\bigl(H^{4k^2-2}N^{-k}\bigr)^{1/(2k-1)}.
\]
A power saving over $N$ for $T(\alpha)$ by this argument therefore requires the exponent of $N$ in $H$ to be smaller than $k/(4k^2-2)$. The term $P^{-1}HM^{2\Delta_s-k}$ in \cite[Lemma~5.1]{Woo1993} cannot be discarded when $2s=k$ and $\Delta_s=k/2$. It is this term that limits the argument there to $k/(4k^2-2)$, even though the formal substitution of $\Delta_k=0$ with $2s=k$ in the exponent of \cite[Theorem~1.2]{Woo1993} would give $k/(4k^2-2k-1)$.

\subsection*{Statement on the use of artificial intelligence}
The second author used Claude \mbox{(Anthropic)} to prepare the original version of this paper. At his suggestion, Claude worked out the proofs, carried out the calculations and wrote the text, and earlier drafts were revised in the light of referee reports generated by Gemini, Claude Opus~5.5 and ChatGPT Astra. For that version the authors confirmed that the arguments of the proofs appeared to be correct. ChatGPT (OpenAI) assisted in developing the additional results and revising the proofs, and Claude reviewed and edited the present version. The paper has not been formally verified.

\bibliographystyle{amsbracket}

\end{document}